\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A large sieve for differences of products and triple convolutions in arithmetic progressions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\SW}{Siegel--Walfisz}
\newcommand{\ph}{\varphi}
\newcommand{\LL}{\mathcal L}
\newcommand{\QQ}{\mathfrak q}

\newcommand{\E}{\mathbb E}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\St}{\mathop{\sum}\nolimits^{*}}
\newcommand{\Klo}{\mathcal K}

\newcommand{\BA}{\mathcal B}

\newcommand{\BP}{\mathcal P}

\newcommand{\cond}{\operatorname{cond}}
\newcommand{\Aq}{\mathfrak a_q}

\newcommand{\xc}{\mathcal X}
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\tup}{\mathfrak t}
\makeatletter
\renewcommand*\l@section{\vskip4.4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries A large sieve for differences of products\\[3pt]
and triple convolutions in arithmetic progressions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $a$ be a fixed nonzero integer. We estimate the
sum of absolute discrepancies in the class of $a$ over
all moduli $q\sim Q$ coprime to $a$ for a convolution of
three sequences of lengths $K,L,M$, with $KLM\asymp x$.
The three sequences are bounded by a fixed power of the
divisor function. We assume a
Siegel--Walfisz condition on either the convolution of the
first two or the third sequence.
For $K\ge L$, $Q\ge\sqrt x$ and $KL\ge Q(\log x)^C$, we
obtain arbitrary logarithmic savings if
\[
             QK\le x^{1-\varepsilon},\qquad
             Q(KL)^{5/2}\le x^{2-\varepsilon}.
\]
A more general estimate includes $(K,L,M)=(x^{0.368},x^{0.268},
x^{0.364})$ for $Q=x^{0.501}$.
Removing characters of conductor up to a small power of
$x$ gives a power saving for arbitrary divisor-bounded
sequences in the interior of the range.
The proof uses a large sieve inequality for exceptional
Maass forms at levels divisible by $uv$, with coefficients
supported on differences $hv-ju$.

For the primes alone, at $Q=x^{1/2+\delta}$ the upper
bound we obtain for the limiting mean absolute relative
error with weights $1/\ph(q)$ is $c\delta^3+O_a(\delta^4)$
as $\delta\to0^+$, with $892<c<893$. This improves
the coefficient in a cubic upper bound. Distribution
with relative error tending to zero at a fixed positive
$\delta$ remains open.
\end{abstract}

\begingroup\small\tableofcontents\endgroup
\clearpage
\section{Three factors in a fixed residue class}\label{sec:sizes}

Consider two primes $k,l$ of size $x^{0.299}$ and an integer
$m$ of size $x^{0.402}$. Attach an arbitrary weight
$|\beta_m|\le1$ to $m$. For example, take $\beta_m$ to be the
indicator that $m$ is a product of two primes near
$x^{0.201}$ satisfying a prescribed condition on the pair. For $Q=x^{0.503}$ we will prove
\begin{equation}\label{eq:first}
  \sum_{\substack{q\sim Q\\(q,a)=1}}
  \left|\sum_{k,l,m}\beta_m
      \left(\ind_{klm\equiv a\bmod q}
           -\frac{\ind_{(klm,q)=1}}{\ph(q)}\right)\right|
       \ll_{a,A} \frac{x}{(\log x)^A}
\end{equation}
for every fixed $A>0$. Here and below $a\ne0$ is a fixed
integer, $t\sim T$ means $T<t\le2T$, and the three variables
of the inner sum run over the indicated dyadic intervals.
All moduli coprime to $a$ in the given interval are included.

This example belongs to a family that appears in comparing
an upper and a lower estimate for the primes. When four
primes have sizes $x^u,x^u,x^{1/2-u},x^{1/2-u}$, the two
ways to pair a large prime with a small one both give
a product of size $\sqrt x$. Pairing the two large ones
instead moves the product far enough beyond the modulus
to use dispersion. The question is how large $u$ can be.
Our answer for this approach tends to $3/10$ as the
exponent of $Q$ decreases to $1/2$.

\subsect{Weights}
Let $x$ tend to infinity, $\LL=\log x$ and
$M,K,L\ge1$. Write $\tau$ for the number of positive
divisors. Put $N=KL$ and $MN\asymp x$.
Take complex sequences $\eta_k,\lambda_l,\beta_m$
on the respective dyads $K,L,M$, each bounded in modulus by
$\tau(n)^{B_0}$ at its index $n$, for fixed $B_0>0$.
Let
\[
           \alpha_n=\sum_{\substack{kl=n\\k\sim K,\,l\sim L}}
                                         \eta_k\lambda_l .
\]
Write $\Delta(Q)$ for the left side of \eqref{eq:first}
with the weight $\eta_k\lambda_l\beta_m$ and all
integers $k\sim K$, $l\sim L$, $m\sim M$. There are
no restrictions on the least prime factors of any of
the variables.

For a sequence $\lambda'$ on a dyad $Y$ the
\SW\ condition will mean that for every $A'>0$ and all
$d,r\ge1$, $(b,r)=1$,
\begin{equation}\label{eq:sw}
 \sum_{\substack{n\sim Y\\n\equiv b\bmod r\\(n,d)=1}}\lambda'_n
   -\frac{1}{\ph(r)}
          \sum_{\substack{n\sim Y\\(n,dr)=1}}\lambda'_n
       \ll_{A'} \tau(d)^{B_0} Y\LL^{-A'} .
\end{equation}
This is the convention of \cite[(6.1)]{MayI} for sizes
bounded below by a fixed power of $x$. Increasing $B_0$
is harmless.

\begin{thm}\label{th:triple}
Fix $A,B,\eps>0$. Assume \eqref{eq:sw} either for
$\alpha$ on both $N,2N$ or for $\beta$ on $M$.
For $C$ sufficiently large, suppose
\begin{equation}\label{eq:common}
        \sqrt x\,\LL^{-B}\le Q\le N\LL^{-C},
        \qquad QK\le x^{1-\eps}.
\end{equation}
If $K\ge L$ and
\begin{equation}\label{eq:easy}
                        Q N^{5/2}\le x^{2-\eps},
\end{equation}
then $\Delta(Q)\ll x\LL^{-A}$.
The constants can depend on $a,A,B,B_0,\eps$, on the fixed
comparison constants and on the constants in \eqref{eq:sw}.
\end{thm}

For $K\le N^{3/4}$, the bound on $QK$ in
\eqref{eq:common} follows, with half the margin, from
$Q\le N$ and \eqref{eq:easy}. Indeed
$(QN^{3/4})^2\le QN^{5/2}$. With $K=L=x^u$ and
$Q=x^{1/2+\delta}$, the range for fixed $\delta\ge0$
and $u$ is
\begin{equation}\label{eq:symmetric}
            \frac14+\frac\delta2<u<\frac3{10}-\frac\delta5.
\end{equation}
For two prime intervals, \eqref{eq:sw} follows by fixing
one prime and applying the prime \SW\ theorem to the
interval left for the other. We give the uniformity
details in Section~\ref{sec:profiles}. This proves
\eqref{eq:first} since $0.503+5(0.299)=1.998$.

\subsect{A projected estimate}
Let $a_1\ne0$, $a_2>0$ be coprime integers and
$\Aq=a_1\bar a_2\bmod q$ for $(q,a_1a_2)=1$. For $Z\ge1$ put
\[
 \Pi_Z(n;q,b)=\frac{1}{\ph(q)}
      \sum_{\substack{\chi\bmod q\\ \cond(\chi)\le Z}}
                    \chi(n)\overline{\chi(b)}
\]
for a unit $b$. Here $\cond(\chi)$ denotes the conductor
of $\chi$. This is the projection used by Drappeau
\cite[(3.1)]{DrapFriable}. Consider
\[
   \Delta_Z(Q)=\sum_{\substack{q\sim Q\\(q,a_1a_2)=1}}
      \left|\sum_n\sum_m \alpha_n\beta_m
             \left(\ind_{nm\equiv\Aq\bmod q}
                    -\Pi_Z(nm;q,\Aq)\right)\right|.
\]
For $(a_1,a_2)=(a,1)$, $\Delta_1(Q)=\Delta(Q)$. In the
next theorem the common fraction can vary with $x$.
There is no maximum over the residue class inside the
sum over moduli.

\begin{thm}\label{th:general}
Fix $\eps,B,B_0>0$. Assume only the divisor bounds on
the three sequences. Let
$\sqrt x\,\LL^{-B}\le Q\le N$ and $QK\le x^{1-\eps}$.
Put $\gamma=7/32$ and
\begin{equation}\label{eq:parameters}
 D=\max(1,NK/x),\quad F=QN/x,\qquad
 V=1+\frac{F^2}{LD},\qquad W_1=1+\frac{F^2K^2}{V L^3D^2}.
\end{equation}
Assume
\begin{equation}\label{eq:test}
                 \frac{Q N L^3 D^3}{x^2} V W_1^\gamma
                         \le x^{-\eps}.
\end{equation}
There exist constants $\kappa>0$ and $C_{\log}>0$ such that
for $1\le Z\le x^\kappa$ and $|a_1 a_2|\le x^\kappa$,
\begin{equation}\label{eq:projected}
               \Delta_Z(Q)\ll x\LL^{C_{\log}}
                      \left(\frac1{\sqrt Z}+\sqrt{\frac QN}\right).
\end{equation}
The constants depend only on $\eps,B,B_0$ and the
comparison constants in $MN\asymp x$.
\end{thm}

For $Z=x^\kappa$, $Q\le x^{-\eps}N$ this saves a power
of $x$. On prime moduli the projector then contains
only the principal character, taking $\kappa<1/2$.
The factor $D$ describes the size, up to a small
power, of an auxiliary integer in the proof.

\begin{cor}\label{cor:sw}
Assume the hypotheses of Theorem~\ref{th:general} and the
\SW\ hypothesis of Theorem~\ref{th:triple}. For any fixed
$A>0$ and $Q\le N\LL^{-C}$ with $C$ sufficiently large,
$\Delta_1(Q)\ll x\LL^{-A}$ uniformly in the same fractions.
\end{cor}

\begin{proof}
Choose $Z=\LL^{C_1}$ with $C_1,C$ sufficiently large for
\eqref{eq:projected}. For a nonprincipal character of
conductor $f\le Z$, apply \eqref{eq:sw} to the indicated
factor with $r=f$ and $d=q$, then sum against the
primitive character. The main term vanishes. The result
on a dyad $Y$ is $\ll_{A'} f\tau(q)^{B_0}Y\LL^{-A'}$.
Use the trivial divisor bound in mean on the other factor.
There are $O(Z^2)$ characters to consider per $q$, and
$\sum_{q\sim Q}\tau(q)^{B_0}/\ph(q)\ll\LL^{O(1)}$.
Choosing $A'$ last proves the assertion.
\end{proof}

For $Q=x^{0.501}$, $K=x^{0.368}$, $L=x^{0.268}$ we have
$D=x^{0.004}$, $V\asymp x^{0.002}$, $W_1\asymp x^{0.196}$.
The exponent on the left of \eqref{eq:test} is
$3(0.501)+7(0.636)-6+\gamma(0.196)=-0.002125$.
Each pair among the three lengths has product exceeding
$x^{5/8}$. More generally, with
$N=x^\sigma$, $K=x^{1-\sigma}$, $L=x^{2\sigma-1}$,
$3/5\le\sigma<2/3$, the limiting exponent as
$\log_x Q\downarrow1/2$ is
\[
          7\sigma-9/2+\gamma(4-6\sigma).
\]
Thus every fixed $\sigma$ in $[3/5,58/91)$ admits a fixed
exponent of distribution above $1/2$ in this family.

\begin{proof}[Deduction of Theorem~\ref{th:triple}]
When $D=1$, the left side of \eqref{eq:test} is at most
\[
       \frac{QN}{x^2}L^3
        (1+F^2/L)(1+F^2 N^2/L^5)^\gamma.
\]
At fixed $N$ this bound increases with $L$ since
$3-1-5\gamma>0$. At $L=\sqrt N$ both extra terms inside
parentheses equal $Q^2N^{3/2}/x^2\le QN^{5/2}/x^2$.
For $D>1$ we have $V=1+Q^2/x\ll \LL^{2B} Q^2/x$
and $W_1\le 1+x/L^3$. Hence the bound in question is
\[
    \ll \LL^{2B}\frac{Q^3N^7}{x^6}x^\gamma
    \ll \LL^{2B} N^{-1/2} x^\gamma\le x^{-1/32+o(1)}.
\]
Here $L\ge x^\eps$ follows from \eqref{eq:common}
with $C\ge2B$.
Corollary~\ref{cor:sw} applies with a possibly smaller
fixed margin.
\end{proof}

\section{Comparison and a consequence for primes}\label{sec:history}

\subsect{Previous ranges}
The two dispersion estimates of Bombieri, Friedlander
and Iwaniec \cite[Theorems 3 and 4]{BFII} are central to
the question of three factors. For $K=L=x^u$ the
condition on the product of powers of the two lengths in
their Theorem 3 already requires $7u<2$ up to the
endpoint. In Maynard's treatment of the second method
\cite[Proposition 8.3]{MayI} one needs, among other
conditions,
\[
       KL < x^{153/224-10\eps} Q^{-1/7},\qquad
       QKL^4 < x^{57/32-10\eps}.
\]
See also Li \cite[Lemma 3.4]{LiShift} for an application.
The last test fails in \eqref{eq:first}. The convenience
of \cite[Lemma 8.6]{MayI} is a test mainly on the product.
It asks for $Qx^\eps\le KL\le x^{4/7-\eps}$ and
$L\le K\le(KL)^{3/4}$, with a further upper bound on $Q$.

Li \cite[Propositions 8.6 and 8.7]{LiMulti} revisits
both the spectral parameter and the upper bound on $Q$.
His Proposition 8.6 includes the tests
$K^5L^2<x^{2-\eps}$ and
$K^{5-2\vartheta} L^{2+2\vartheta}<x^{2-\eps}$.
They agree at $K=L$. Proposition 8.7 allows
$Q<x^{4/7-10\eps}$ and retains $KL\le x^{4/7-\eps}$.
In Theorem~\ref{th:triple} the upper exponent on $N$
is instead $(4-2\log_x Q)/5$ up to the margin.
We require only a logarithmic separation at the lower end
and allow \eqref{eq:sw} on either side of the final
convolution, including sequences with small prime divisors.
We work near and above the square root as in \eqref{eq:common}.
These comparisons concern the stated tests for a
specified choice of factors. Regrouping further factors or
using extra regularity of one sequence can lead to different
estimates.

For the projected form, Drappeau \cite[Theorem 3]{DrapFriable}
and Pascadi \cite[Theorem 4.1]{PSmooth},
\cite[Proposition 6.3]{PLevel} obtain power savings with
a small power cutoff on the conductor for $1$-bounded
sequences. In particular \cite[(4.3)]{PSmooth} already
gives explicit dependence on the conductor cutoff,
saving its square root up to logarithms until a power
saving is reached. The estimate \eqref{eq:projected}
allows divisor bounds and quantifies the cost when the
quotient $N/Q$ is small.

To compare the size conditions, both systems
\cite[(3.2)--(3.3)]{DrapFriable} require $7u<2$ up to
the margin for the pair of equal lengths. For the
same pair in \eqref{eq:first}, the conditions
\cite[(4.2)]{PSmooth} and \cite[(6.9)]{PLevel} would
require, respectively,
\begin{align*}
           17(0.299)&\le 3+4(0.503),\\
    (11-5\gamma)0.299 &< 2-2\gamma+(2+\gamma)0.503 .
\end{align*}
Both fail. Either other pair has product $x^{0.701}$,
outside the upper limit $x^{2/3}$ in both results.
The ranges serve different purposes. For example,
\cite[(3.3)]{DrapFriable} allows a much larger numerator
than we use here, and \cite[(4.4)]{PSmooth} reaches
moduli near $x^{66/107}$ for other lengths.

\subsect{The spectral question}
After the dispersion argument the level is divisible
by the product of two variables $u,v$. A Fourier index
on one side is proportional to $hv-ju$. A large sieve at
each level can exploit the form of this difference.
Pascadi \cite[Theorem 3]{PSieve} does this with smooth
weights and exponential phases on $h,j$. An important
precedent for averaging over levels with coefficients
depending on the level is \cite[Theorem 4.1]{PascadiFractions}.
The coefficients there are smooth weights times phases
$\e(tn/q)$ with $t$ depending on the level $q$.
See also the geometric argument in Grimmelt and
Merikoski \cite[Section 1.2]{GQ}.

Here even the support of the coefficients varies with the
factorization of the level. We return to the geometric
side of the Kuznetsov formula before taking absolute
values across levels. At fixed small indices, the part of
a Kloosterman sum away from $uv$ becomes a sum of products
of two finite Fourier transforms. We bound their second
moments. The primes dividing $uv$ need a different
calculation because a modulus in the formula may carry
higher powers of these primes than $uv$ does.
The estimate in Section~\ref{sec:sieve} permits arbitrary
weights of the two small indices jointly and separate
dependence on the two large indices. This lets us keep
the auxiliary integers of \cite[Proposition 14.4]{MayI}
and \cite[Section 5]{PSmooth} through the spectral
argument.

\subsect{Where the average enters}
Here are the sizes in \eqref{eq:first} for one part
of the argument. Write $T=K=L=x^{0.299}$.
The dispersion sum pairs products of size $N=T^2$ in
the same residue class. Their difference divided by the
modulus has size at most
a constant times $R=N/Q=x^{0.095}$. The first
Poisson summation gives frequencies of size
$H=Q/M=x^{0.101}$ up to logarithms. Take the case
of coprime indices $u,v\sim T$, level $uv$, and no
auxiliary factors. Consider the largest frequency
scales on both sides of the trace formula,
\[
                 U=HT=x^{0.400},\qquad J=TR=x^{0.394}.
\]
The sum of Kloosterman sums is then at scale $NT$
in the generalized modulus. The two spectral weights
need parameters with product $(NT)^2/(UJ)=x$
to absorb the exceptional contribution.
On the side with the additive phase of denominator
of order $R$, the parameter $T^2/R=x^{0.503}$ is
available for bounded Fourier shifts. The other side
would still need $x^{0.497}$. Averaging over $u,v$
permits exactly $T^2/H=x^{0.497}$ there, by
Theorem~\ref{th:sieve}. With these choices the cost
in Section~\ref{sec:average}, relative to the required
bound for the sum of squares, is
\[
           \frac{H\sqrt{TR}}T=x^{-0.001}.
\]
The proof treats smaller frequencies, common divisors,
unbounded Fourier shifts and the other levels as well.

\subsect{The loss for the prime count}
Let $\pi(X;q,a)$ count primes up to $X$ in the given
class. For $q\sim Q$ coprime to $a$ put
\[
 Z_q(X)=\frac{\ph(q)\pi(X;q,a)}{\pi(X)}-1,\qquad
 {\mathbb P}(q)=
  \frac{1/\ph(q)}{\sum_{r\sim Q,\,(r,a)=1}1/\ph(r)} .
\]
Write $\omega$ for Buchstab's function, given by
$u\omega(u)=1$ on $[1,2]$ and $(u\omega(u))'=\omega(u-1)$
for $u>2$.

\begin{thm}\label{th:prime}
With $Q=X^{1/2+\delta}$, as $\delta\to0^+$,
\begin{equation}\label{eq:cubic}
  \limsup_{X\to\infty}\E\abs{Z_q(X)}
   \le \frac{80}{3}\omega(5)\big(32+96\log(4/3)\big)\delta^3
             +O_a(\delta^4).
\end{equation}
The coefficient on the right is between $892$ and $893$.
At exponent $0.502$, outside $O_{a,A}(Q(\log X)^{-A})$
moduli for every $A>0$, one has for large $X$
\[
       0.99196 < \frac{\ph(q)\pi(X;q,a)}{\pi(X)} < 1.000263 .
\]
\end{thm}

In \cite[Theorem 14.1]{Profiles} the factor in parentheses
in \eqref{eq:cubic} was $44+96\log(3/2)$ and the coefficient
was between $1241$ and $1242$. The new factor comes from
moving the lower limit in one integral from $2/7$ to
$3/10$. For $3/10<u<1/3$, the four primes discussed at
the beginning still present a problem. In fact the
contribution of the regular spectrum to the present
bound already reaches its limit at $u=3/10$ as
$\delta\to0$. Removing exceptional eigenvalues alone
would leave this limitation in place.

\section{A large sieve with two varying factors of the level}\label{sec:sieve}

Use $\e(t)=\exp(2\pi\mathrm i t)$, $\e_c(t)=\e(t/c)$, and
$\bar z$ for an inverse modulo the indicated modulus.
Put
\[
 S(m,n;c)=\St_{z\bmod c}\e_c(mz+n\bar z),\qquad
 \Klo(m,n;c)=c^{-1/2}S(m,n;c).
\]
The star restricts the sum to units. Both sums are one at
$c=1$. Write $A_1\preccurlyeq A_2$ for
$|A_1|\ll_\varpi x^\varpi A_2$ for every $\varpi>0$.
In uses of this notation all size parameters, their
reciprocals and integer indices are polynomially bounded
in $x$, with fixed polynomial bounds. Real frequencies
in phases are unrestricted. In this section and the next two, $a$ may be
any nonzero integer in the polynomial range. We display
its cost explicitly.

We use the normalization of Deshouillers and Iwaniec
\cite{DI82}, as in \cite[(3.9), (3.15)]{PSieve}. At level
$\QQ$ let $f$ run through an orthonormal basis of Maass
cusp forms of weight zero and trivial character on
$\Gamma_0(\QQ)$, with Laplace eigenvalues $\lambda_f$.
At a cusp $\mathfrak a$ we take the coefficients in
\[
 f(\sigma_{\mathfrak a}(x_0+\mathrm i y))
   =\sqrt y\sum_{n\ne0}\rho_{f,\mathfrak a}(n)
       K_{\mathrm i\kappa_f}(2\pi|n|y)\e(nx_0),\qquad
        \kappa_f^2=\lambda_f-1/4 .
\]
Write $\sum_{f(\QQ)}^{\rm exc}$ for the sum over
$0<\lambda_f<1/4$ and set
$\theta_f=\sqrt{1/4-\lambda_f}$ in this sum. The
Kim--Sarnak bound gives $\theta_f\le7/64=\gamma/2$
\cite[Appendix 2]{Kim}, \cite[Theorem C]{PSieve}.

\begin{thm}\label{th:sieve}
Let $H,T,U\ge1/2$, $Y\ge1$, and $g$ be a positive
integer. Let $A,B$ be coprime squarefree positive
integers with $A\asymp B$. Use the triples
\begin{equation}\label{eq:triples}
 u,v\sim T,\quad u\ne v,\quad (u,v)=(A,u)=(B,v)=1,\quad
 s\ge1,\quad s\mid u-v,\qquad \QQ=sgABuv.
\end{equation}
For $0<|h|,|j|\le 2H$ let $c_{h,j}$ be complex numbers,
and let $p_{h,j}(u)$ and $p'_{h,j}(v)$ be complex weights of
modulus at most one. Set
\[
    a_{u,v}(m)=\sum_{a(Ahv-Bju)=m}
                       c_{h,j}p_{h,j}(u)p'_{h,j}(v).
\]
For every common $\zeta\in\R$ and any subset of the
triples \eqref{eq:triples}, we have
\begin{align}
 &\sum_{u,v,s}\ \sum_{f(\QQ)}^{\rm exc}
      Y^{2\theta_f}
     \left|\sum_{m\sim U}a_{u,v}(m)\e(m\zeta/U)
                          \rho_{f,\infty}(m)\right|^2
       \notag\\
 &\qquad\preccurlyeq
 \left\{
   \left(1+\frac U{gABT^2}\right)
   \left(1+\frac H{T\max(A,B)}\right)T^2
    +|a|^2H^2\left(\frac T{\sqrt{AB}}+\frac{UY}{T^2 AB}\right)
 \right\}\sum_{h,j}|c_{h,j}|^2 .\label{eq:sieve}
\end{align}
\end{thm}

For example, take $a=A=B=g=1$, $H\le\sqrt T$ and
$U\asymp HT$. We may take $Y=T^2/H$ at cost
$\preccurlyeq T^2\sum|c_{h,j}|^2$, the same bound as
for $Y=1$. For comparison set $s=1$. At an
individual level $uv$ the range guaranteed by
\cite[(1.9)]{PSieve} for smooth weights with zero phases
and these sizes is $Y\ll T/H$. In particular when
$H\asymp\sqrt T$ it is $Y\ll T^{1/2}$. The ranges in
\cite[(9.3)]{Pas} and \cite[(1.4)]{BP} are of the same
order at this point, under their respective hypotheses.
Indeed $U\asymp\QQ^{3/4}$, and the two minima in the
first of these formulas are bounded by $\QQ^2/U^{7/3}$
and $\QQ^{7/4}/U^2$. The range here is $Y\ll T^{3/2}$
for the sum over levels. These are comparisons of upper
bounds with the same sizes.

\begin{proof}[Proof of Theorem~\ref{th:sieve}, first step]
By positivity take all the triples. Since $(Av,Bu)=1$,
the pairs $(h,j)$ giving one difference lie on a
progression of step $(Bu,Av)$. Cauchy's inequality gives
\[
 \sum_{m\sim U}|a_{u,v}(m)|^2
    \ll \left(1+\frac H{T\max(A,B)}\right)\sum_{h,j}|c_{h,j}|^2 .
\]
Each pair $u,v$ occurs with at most $\tau(|u-v|)$
choices of $s$. Thus the ordinary spectral large sieve
\cite[Lemma H]{PSieve} gives the first term of
\eqref{eq:sieve} for bounded $Y$.

For larger $Y$, choose a fixed nonnegative smooth
function $\Phi$ compactly supported in $(0,\infty)$ with
positive integral. Use the proof of
\cite[Corollary I, (3.29)--(3.33)]{PSieve} at the cusp
$\infty$. Besides an error covered by the first term in
\eqref{eq:sieve}, it suffices to bound the absolute value of
\begin{align}
 \sum_{u,v,s}\ \sum_{\substack{C\ge1\\gsAB\mid C}}
   \sum_{m,n\sim U}
    &a_{u,v}(m)\overline{a_{u,v}(n)}
       \e((m-n)\zeta/U) \notag\\[-2pt]
   &{}\times\frac{S(m,n;Cuv)}{Cuv}\,
              \Phi\left(\frac{\sqrt{mn}\,Y}{Cuv}\right).
                       \label{eq:geom}
\end{align}
Here the absolute value is taken after adding the
levels. To justify this order we use the identity in
\cite[(3.33)]{PSieve}. At all the exceptional parameters
the transform of the same test has one sign, and its
modulus divided by $\cosh(\pi\kappa_f)$ is at least
$c_\Phi Y^{2\theta_f}$ for a common $c_\Phi>0$.
Only the common sign matters since we use the absolute
value of the sum.

We give details of the uniformity near $\theta_f=0$.
Write $w=2\theta_f$ and $t\asymp Y^{-1}$. In the series
for $J_\alpha(t)=(t/2)^\alpha b(\alpha,t)$ we have
$b(\alpha,t)=1/\Gamma(1+\alpha)+O(t^2)$, also after
one differentiation in $\alpha$, uniformly for
$|\alpha|\le7/32$. Indeed the remaining terms and their
derivatives converge absolutely and uniformly for
$0\le t\le1$ after extraction of $t^2$. Thus for
sufficiently small $t$, $b$ is bounded below by a
positive constant and its logarithmic derivative is
bounded. In particular
\[
  0<\frac{J_w(t)}{J_{-w}(t)}
                 \le(t/2)^{2w}\exp(O(w))\le\exp(-w).
\]
The two Bessel functions in \cite[(3.18)]{PSieve}
therefore have difference of fixed sign and modulus
$\gg w t^{-w}$. Division by $\sin(\pi w/2)$ and
integration against $\Phi(tY/(4\pi))\dd t/t$ prove
the assertion. The factor $\cosh(\pi\kappa_f)$ is
bounded above and away from zero.

Sum the spectral identities with this common orientation.
The other parts are bounded absolutely using Lemma H
as in the proof there, at a cost
$\preccurlyeq(1+U/\QQ)\sum_m|a_{u,v}(m)|^2$ per triple.
We used \cite[(3.13)]{PSieve} and the symmetry and reality
of $S(m,n;c)$.

Set $D_0=UY/T^2$. There is nothing to bound unless
$C\asymp D_0$. We will bound \eqref{eq:geom} by
\begin{equation}\label{eq:goal}
      \preccurlyeq
      |a|^2 H^2\left(\frac{T}{\sqrt{AB}}+\frac{D_0}{AB}\right)
                               \sum_{h,j}|c_{h,j}|^2 .
\end{equation}
The next two sections carry this out.
\end{proof}

\section{Separating the two factors}\label{sec:sep}

Open both coefficients in \eqref{eq:geom}. Fix $C$ and
the four nonzero small indices $h,j,i,k$, so that
\[
           m=a(Ahv-Bju),\qquad n=a(Aiv-Bku).
\]
We first separate all factors except the Kloosterman sum.
The normalizing factor after passing to $\Klo$ is
$(Cuv)^{-1/2}$, from which we take out $1/(T\sqrt{D_0})$.
A smooth function of $m/U,n/U,u/T,v/T$ with uniformly
bounded derivatives remains from this factor and $\Phi$.
Indeed $UY/(CT^2)\asymp1$. Multiply by smooth cutoffs
equal to one on the four dyads and supported in compact
subintervals of $(0,\infty)$. Fourier inversion now costs
a bounded integral of absolute values.

The sharp tests on $m,n$ can be left in addition to
these cutoffs and then expanded on an integer period
larger than twice the full range of the two linear forms
and the intervals. The sum of the moduli of the normalized
Fourier coefficients of an interval on this period is
$O(\log(2x))$ by the geometric series bound. Every
resulting phase, including the original phase in $\zeta$,
separates in $u,v$. For $s\mid u-v$ use normalized
additive orthogonality. There are at most $\tau(C)$
choices of $s$ for this $C$. The exclusion of equality
can also be represented by subtracting an equality
test by orthogonality on a period larger than $2T$.

\subsect{Common prime powers}
Write $C=C_0C_1C_2$, putting in $C_1$ all prime powers
in $C$ at primes dividing $u$, and in $C_2$ those at
primes dividing $v$. Then $(C_0,uv)=1$ and
\[
 \gamma_1=\rad(C_1)\mid u,\quad
 \gamma_2=\rad(C_2)\mid v,\quad (v,C_1)=(u,C_2)=1,
\]
where $\rad$ is the product of the distinct prime
divisors and $\rad(1)=1$. For any fixed $C$ there are
$\preccurlyeq1$ possible factorizations. We will also
sum explicitly over the $C_i$. Since $AB\mid C$, we have
\begin{equation}\label{eq:dilation}
 A_0=(A,C_0),\quad A_2=A/A_0\mid C_2,\qquad
 B_0'=(B,C_0),\quad B_1=B/B_0'\mid C_1 .
\end{equation}
We use $B_0'$ locally to distinguish this divisor from
the bound on the weights in Section~\ref{sec:sizes}.

By the Chinese remainder theorem the three factors of
$\Klo(m,n;Cuv)$ are
\begin{align}
 &\Klo\big(a(Ah\bar u-Bj\bar v)\overline{C_1C_2},
          a(Ai\bar u-Bk\bar v)\overline{C_1C_2};C_0\big),
                                      \label{eq:mainlocal}\\
 &\Klo\big(a(Ah-Bju\bar v)\overline{C_0C_2},
          a(Ai-Bku\bar v)\overline{C_0C_2};uC_1\big),
                                      \label{eq:firstlocal}\\
 &\Klo\big(a(Ahv\bar u-Bj)\overline{C_0C_1},
          a(Aiv\bar u-Bk)\overline{C_0C_1};vC_2\big).
                                      \label{eq:lastlocal}
\end{align}
In particular \eqref{eq:firstlocal} only needs the class
$b$ of $v$ modulo $C_1$. For any unit class $b$ one may
use a lift coprime to $u$, since the inverse in this
expression is multiplied by $u$. Likewise
\eqref{eq:lastlocal} uses only the class $c$ of $u$
modulo $C_2$.

For the bound below impose all one-variable restrictions
from the chosen factorization. Remove $(u,v)=1$ using
$\sum_{d\mid u,v}\mu(d)$. Only $(d,C)=1$ is possible.
This insertion is made on the product of the three
displayed expressions, defined separately using the unit
lifts just described. It agrees with the original sum
on coprime pairs. There is no use of a Chinese remainder
identity with noncoprime moduli on the enlarged domain.

\subsect{Cost of the local factors}
By the Weil bound for Kloosterman sums
\cite[Chapter 11]{IK}, the square of the modulus of
\eqref{eq:firstlocal} is
\[
     \preccurlyeq |a| G_u(b),\qquad G_u(b)=(Ahb-Bju,Aib-Bku,uC_1).
\]
The right side is independent of the chosen unit lift.
Indeed for each prime dividing $u$ the two arguments
can be multiplied by the inverse of $b$ before taking
the common divisor with $uC_1$.

\begin{lem}\label{lem:local}
For every allowed $u$,
\begin{equation}\label{eq:local}
       \St_{b\bmod C_1}G_u(b)\preccurlyeq C_1(h,i).
\end{equation}
The corresponding sum for \eqref{eq:lastlocal} is
$\preccurlyeq C_2(j,k)$.
\end{lem}

\begin{proof}
Fix $d_1\mid uC_1$ and set $d_0=(d_1,h,i)$.
Since $(A,uC_1)=1$, the difference of any two solutions
to $d_1\mid G_u(b)$ is divisible by $d_1/d_0$.
Existence of a solution implies $(d_1,u)\mid h,i$
by the unit condition. It follows that
$d_1/d_0\mid C_1$. There are at most $C_1 d_0/d_1$
classes. Summing this bound with weight $d_1$ over the
divisors proves \eqref{eq:local}. The second assertion
uses $(B,vC_2)=1$.
\end{proof}

Denote by $w_u(b)$ the product of \eqref{eq:firstlocal}
and all other separated $u$-weights of modulus at most
one, excluding $c_{h,j},\overline{c_{i,k}}$.
Use $w'_v(c)$ on the other side. With $d$ as above,
$d\gamma_1\mid u$ and $d\gamma_2\mid v$. We have
\begin{align}
 \St_{b\bmod C_1}\St_{c\bmod C_2}
        \sum_{u\equiv c\bmod C_2}|w_u(b)|^2
       &\preccurlyeq \frac{|a|TC_1}{d\gamma_1}(h,i),
                                     \label{eq:u2}\\
 \St_{b\bmod C_1}\St_{c\bmod C_2}
        \sum_{v\equiv b\bmod C_1}|w'_v(c)|^2
       &\preccurlyeq \frac{|a|TC_2}{d\gamma_2}(j,k).
                                     \label{eq:v2}
\end{align}
Indeed $O(T/(d\gamma_1))$ multiples are available on the
first side, and $c$ is determined for each of them.
Now sum \eqref{eq:local}. The other side is identical.

\section{Two finite Fourier transforms}\label{sec:fibres}

We now exploit the variation of $u$ and $v$ in
\eqref{eq:mainlocal}. For a positive integer $q$ write
$d_*(q)=\prod_{p^\nu\Vert q}p^{\lfloor\nu/2\rfloor}$.
Let $F_q(h,i)$ be the largest size of a fibre of the map
\[
      z\longmapsto a(hz+i\bar z)\pmod q
              \quad\text{on }(\mathbb Z/q\mathbb Z)^\times .
\]

\begin{lem}\label{lem:fibres}
We have
\begin{equation}\label{eq:fibres}
     F_q(h,i)\preccurlyeq |a|d_*(q)(h,i,q),\qquad
     \sum_{n\le t}d_*(bn)\preccurlyeq t
               \quad (t\ge1,\ b\text{ squarefree}).
\end{equation}
\end{lem}

\begin{proof}
For the first part solve $ahz^2-wz+ai\equiv0\bmod q$
on the units, separately at each prime power. Remove
the common content of the three coefficients with
that power and count lifts trivially. The total content
is at most $|a|(h,i,q)$. For the primitive congruence
at $p^\nu$, if the leading coefficient is a unit we
complete the square. For $p$ odd, a square congruence
has at most $2p^{\lfloor\nu/2\rfloor}$ roots. At right
side zero this follows by counting multiples of
$p^{\lceil\nu/2\rceil}$, and at valuation $2b'<\nu$
there are at most two unit roots modulo $p^{\nu-2b'}$
and $p^{b'}$ lifts per root. At $p=2$ multiply through
by four times the leading coefficient and work modulo
$2^{\nu+2}$. The bound of four for unit square roots
gives $O(2^{\lfloor\nu/2\rfloor})$ possibilities.
If the constant coefficient is a unit, inversion of
$z$ also allows this argument. Otherwise, when neither
extreme coefficient is a unit, the linear coefficient
is a unit and the simple root bound suffices.
Multiplication of the absolute constants costs
$\preccurlyeq1$.

For the other assertion use $d_*(bn)\le\sum_{d^2\mid bn}d$.
As $(d^2,b)=(d,b)$, the sum is at most
\[
              t\sum_{d\le\sqrt{bt}}\frac{(d,b)}d
                   \ll t\tau(b)(1+\log(bt)).
\]
\end{proof}

\subsect{Parseval in the two columns}
Keep the two classes $b,c$ of Section~\ref{sec:sep}
fixed. Open \eqref{eq:mainlocal} and use Cauchy's
inequality on the unit $z\bmod C_0$. With
$\xi_0=\overline{C_1C_2}$ modulo $C_0$ the first
square is
\[
 \St_{z\bmod C_0}\left|\sum_{u\equiv c\bmod C_2}
      w_u(b)\,\e_{C_0}\big(aA\xi_0(hz+i\bar z)\bar u\big)\right|^2 .
\]
This phase is defined modulo $q_1=C_0/A_0$ with
multiplier $(A/A_0)\xi_0$ a unit there. Each unit
modulo $q_1$ has at most $A_0$ lifts. Regroup its
images and apply Parseval modulo $q_1$. The last
display is bounded by
\[
 A_0 F_{q_1}(h,i)\,q_1
     \sum_{w\bmod q_1}\left|
          \sum_{\substack{u\equiv c\bmod C_2\\
                          \bar u\equiv w\bmod q_1}}w_u(b)
                         \right|^2
  \ll F_{q_1}(h,i)\left(C_0+\frac{A_0T}{C_2d\gamma_1}\right)
                 \norm{w(b)}_2^2 .
\]
The norm is on the indicated class modulo $C_2$.
Indeed a fixed inverse fixes $u$ in a single class
modulo $q_1 C_2 d\gamma_1$, using $(d,C)=1$.
For the other square take $q_2=C_0/B_0'$, and exchange
the two columns.

Sum the product of the square roots over $b,c$ by
Cauchy's inequality, including $C_0^{-1/2}$ from
\eqref{eq:mainlocal} and $1/(T\sqrt{D_0})$ from
Section~\ref{sec:sep}. By \eqref{eq:u2}, \eqref{eq:v2}
and \eqref{eq:fibres}, since $C_0C_1C_2\asymp D_0$,
the result for these small indices is
\begin{equation}\label{eq:eachC}
 \preccurlyeq
 \frac{|a|^2(h,i)(j,k)\sqrt{d_*(q_1)d_*(q_2)}}
      {d C_0\sqrt{\gamma_1\gamma_2}}\,
 \sqrt{\left(C_0+\frac{A_0 T}{C_2\gamma_1}\right)
       \left(C_0+\frac{B_0' T}{C_1\gamma_2}\right)} .
\end{equation}
Here we dropped $d$ from inside the square root.
The calculation includes $C_0=1$, with the transform
on a one-element group.

\begin{proof}[Completion of the proof of Theorem~\ref{th:sieve}]
The sum over $d\le2T$ is logarithmic. The symmetric
matrix $(h,i)(j,k)$ on pairs of small indices has row
sums $\preccurlyeq H^2$, by summing divisors of $h,j$
and using $i,k\ne0$. Against $|c_{h,j} c_{i,k}|$ this
costs $\preccurlyeq H^2\sum |c_{h,j}|^2$ by
$2|z w|\le |z|^2+|w|^2$.

Fix the divisors in \eqref{eq:dilation} and $C_1,C_2$.
Since $C_0=A_0 B_0' n$, the sum of
$\sqrt{d_*(q_1)d_*(q_2)}/C_0$ over its dyad costs
$\preccurlyeq 1/(A_0 B_0')$ by Lemma~\ref{lem:fibres}
and Cauchy's inequality. In the last root of
\eqref{eq:eachC} replace $C_0$ by a constant times
$D_0/(C_1 C_2)$. The functions of $C_1,C_2$ that occur
after expansion by $\sqrt{r+t}\le\sqrt r+\sqrt t$ are
\[
          f_1(n)=\frac{1}{n\sqrt{\rad(n)}},\qquad
          f_2(n)=\frac{1}{\sqrt n\,\rad(n)} .
\]
Both series converge. For either function the sum on
positive powers of $p$ is $O(p^{-3/2})$. Hence its
sum over multiples of squarefree $b$ is
$\preccurlyeq b^{-3/2}$, by retaining only positive
powers at the primes of $b$. Apply this with $B_1$ for
$C_1$ and $A_2$ for $C_2$. The remaining cost is
\[
 \preccurlyeq
 \frac{D_0+\sqrt{D_0T}(\sqrt{A_0}+\sqrt{B_0'})
                      +T\sqrt{A_0 B_0'}}
      {A_0 B_0'(A_2 B_1)^{3/2}}
 \ll \frac{D_0}{AB}+\frac T{\sqrt{AB}} .
\]
The last step uses $A\asymp B$ and $A_0 B_0' A_2 B_1=AB$.
There are $\preccurlyeq1$ choices of the divisors.
This proves \eqref{eq:goal}.
\end{proof}

\section{Using the same Fourier integral at different levels}\label{sec:spectral}

For clarity we record the form of the spectral reduction
we need. It follows the proof of
\cite[Corollary 16, pp.~34--35]{PSieve}. It matters here
that two integrations in that proof can be made outside
the sums over the levels, even though the smooth functions
are different.

Let $(s,P)=1$, $\QQ=sP$, with $s,P$ positive integers.
For $N_1,U,J\ge1/2$ put $C_*=N_1\sqrt P$ and
$X_*=C_*/\sqrt{UJ}$. Suppose $X_*\ge1$. With $\omega_0$
real, $W\ge1$ integral, $W\omega_0\in\mathbb Z$, take
\begin{equation}\label{eq:kernel}
 \mathcal S=\sum_{m\sim U,\,n\sim J}
 d_m\,\e(n\omega_0)
       \sum_{\substack{c\ge1\\s\mid c,\ (c,P)=1}}
 S(m\bar P,\pm n;c)
     \Phi\left(\frac mU,\frac nJ,\frac c{N_1}\right).
\end{equation}
All smooth functions $\Phi$ in this section have support
in a fixed compact subset of $(0,\infty)^3$ and uniform
bounds for all derivatives. Define
\begin{align*}
 A_f(\zeta)&=\sum_{m\sim U}d_m\,\e(m\zeta/U)\rho_{f,\infty}(m),\\
 B_f(\xi)&=\sum_{n\sim J}\e(n\omega_0+n\xi/J)
                                    \rho_{f,1/s}(\pm n),\\
 \mathcal I(G)&=\iint_{\R^2} G(\zeta,\xi)
             \frac{\dd\zeta\,\dd\xi}{(1+\zeta^4)(1+\xi^4)} .
\end{align*}

\begin{lem}\label{lem:kernel}
Up to conjugating the Fourier coefficients in either sum
as required by the trace formula,
\begin{align}
 \frac{|\mathcal S|}{C_*}
 &\preccurlyeq
    \sqrt{(1+U/\QQ)(1+J/\QQ)}\norm{d}_2\sqrt J
   +\mathcal I\left(\sum_{f(\QQ)}^{\rm exc}
         X_*^{2\theta_f}|A_f(\zeta) B_f(\xi)|\right).
                                    \label{eq:kernelbound}
\end{align}
Moreover, for $Y_2=\max(1,\QQ/(W(1+|\xi|)^2))$,
\begin{align}
   \sum_{f(\QQ)}^{\rm exc}Y_2^{2\theta_f}|B_f(\xi)|^2
       &\preccurlyeq (1+J/\QQ)J, \label{eq:second}\\
   \sum_{f(\QQ)}^{\rm exc}\max(1,\QQ/U)^{2\theta_f}|A_f(\zeta)|^2
       &\preccurlyeq (1+U/\QQ)\norm d_2^2 . \label{eq:firstsieve}
\end{align}
\end{lem}

\begin{proof}
Use \cite[Lemma B, (3.12)]{PSieve} with the scaling
matrices (3.9) there. The generalized modulus between
$\infty$ and $1/s$ is $c\sqrt P$ for $s\mid c$, $(c,P)=1$.
The corresponding Kloosterman sum is exactly the one in
\eqref{eq:kernel}. Both cusp parameters are $1/\QQ$.
For $x_1=m/U$, $x_2=n/J$, $y=X_*\sqrt{mn}/(c\sqrt P)$,
set
\[
  \Psi(x_1,x_2;y)
    =\frac{\sqrt{x_1x_2}}{y}
               \Phi(x_1,x_2,\sqrt{x_1x_2}/y).
\]
The original smooth weight equals $C_*/(c\sqrt P)$ times
$\Psi$. Take its Fourier representation in $x_1,x_2$ with
frequencies $\zeta,\xi$. The support in $y$ stays in
a fixed compact subinterval of $(0,\infty)$.
After multiplication of the transform by
$(1+\zeta^4)(1+\xi^4)$ all derivatives in $y$ are
uniformly bounded by integration by parts.
Consequently the test in the trace formula, as a
function of $4\pi\sqrt{mn}/(c\sqrt P)$, is supported at
scale $1/X_*$ and has derivatives of order $b$ bounded
by $O_b(X_*^b)$.

Apply \cite[Proposition E and Lemma D]{PSieve}.
For the real spectral parameters, the continuous
spectrum and the holomorphic forms the transforms cost
$\preccurlyeq1$ at bounded parameter and $O(R^{-5/2})$
at dyadic height $R\ge2$. By Cauchy's inequality and
Lemma H there, the two squared norms up to height $2R$
are bounded, up to $x^{o(1)}$, by
$(R^2+U/\QQ)\norm d_2^2$ and $(R^2+J/\QQ)J$ in the
respective spectral measures. The resulting dyadic sum
converges. At parameter zero take the continuous limit.

For exceptional forms the transforms cost
$\ll(1+\log X_*)X_*^{2\theta_f}$. Indeed for small
$t\asymp1/X_*$ and $w=2\theta_f$, differentiating
the series used in Section~\ref{sec:sieve} gives
$|J_w(t)-J_{-w}(t)|\ll w(1+|\log t|)t^{-w}$. For the
opposite sign use
\[
  K_w(t)=\int_0^\infty \exp(-t\cosh y)\cosh(wy)\dd y
                   \ll(1+|\log t|)t^{-w}
\]
by splitting at $\log(2/t)$. On compact subintervals
of $(0,\infty)$ the kernels are uniformly bounded
after the removable singularity in the first transform
is filled in. This gives \eqref{eq:kernelbound}.

For \eqref{eq:second} apply \cite[Theorem 2, (1.7)]{PSieve}
with scalar one. In the minimum there the choice $t=W$
gives
\[
       W+J\norm{W(\omega_0+\xi/J)}_{\R/\mathbb Z}
                          \le W(1+|\xi|).
\]
This covers $Y_2>1$. Use Lemma H at $Y_2=1$.
For \eqref{eq:firstsieve} use Theorem A there.
One can use a real orthonormal basis for the Maass
forms, so $\rho_{f,\mathfrak a}(-n)
=\overline{\rho_{f,\mathfrak a}(n)}$. Conjugating a sum
and reversing its phases preserves these bounds. It also
preserves the form of the weights in
Theorem~\ref{th:sieve}, with $\zeta$ possibly replaced
by $-\zeta$ throughout.
\end{proof}

We will use \eqref{eq:firstsieve} only when two indices in
the dispersion argument coincide. In the other case we
sum the second term of \eqref{eq:kernelbound} over
the tuples specifying the levels and apply Cauchy's
inequality to the joint sum over tuples and forms at
fixed $\zeta,\xi$. This leaves a common modulation in
Theorem~\ref{th:sieve}.

\section{Centering the lifted classes}\label{sec:centering}

We prove Theorem~\ref{th:general}. The factor
$QN L^3D^3/x^2$ in \eqref{eq:test} is at least
$QN^7/x^5$, so
\begin{equation}\label{eq:sizebound}
          N\le x^{9/14+o(1)},\qquad M\ge x^{5/14-o(1)} .
\end{equation}
We also have $L=N/K\ge x^\eps/\LL^{2B}$ and
$L^3\le x^2/(QN)\le x\LL^{2B}$, so $K,L,M$ all
have polynomial lower bounds.

\subsect{Three small exponents}
Fix $0<\nu<\min(1/200,\eps/20)$.
We use two smaller positive exponents $\xi_0,\kappa$,
with $3\xi_0<2\nu$ and $2\kappa<\xi_0$. We first
choose $\xi_0$ sufficiently small in terms of $\eps,\nu$,
then $\kappa$ sufficiently small in terms of all three.
Throughout the proof the constants in exponents
$O(\xi_0)$ and $O(\kappa)$ are independent of these two
small parameters. Set
\[
   E=\begin{cases}
       1,& NK/x\le x^{-\nu},\\
       x^{2\nu}D,& NK/x>x^{-\nu}.
      \end{cases}
\]
Take $\BP=\{1\}$ in the first case and the primes in
$(E,2E]$ in the second. In particular
$|\BP|\gg E/\LL$ and
\begin{equation}\label{eq:aux}
     E\le x^{2\nu}D,\qquad
     \frac{NK}{xE}\le x^{-\nu},\qquad
     \frac{QE}{N}\le
       \begin{cases}
             Q/N,& E=1,\\
             x^{3\nu-\eps},& E>1 .
        \end{cases}
\end{equation}
The last bound uses $D\le x^\nu NK/x$ when $E>1$.

\subsect{The second moment}
We follow the auxiliary modulus argument of
\cite[Proposition 14.4]{MayI} in the setting of a
projected main term as in \cite[Proposition 5.1]{PSmooth}.
We write the centering as a projection on the lifted
modulus itself. This will give a convenient expression
for the zero frequency even when $E=1$ and $N/Q$ is
only logarithmic. In the nonzero frequencies we keep
pairs of integers having small common prime divisors.

Split $\alpha$ between the dyads $N_1=N,2N$ and
linearize the absolute values for each dyad with
coefficients of modulus at most one on $q$.
Write $S$ for the resulting sum for one $N_1$.
Insert $(n,e)=1$ on this dyad and average over
$e\in\BP$. If $E>1$ this costs
\begin{equation}\label{eq:insert}
                \ll x\LL^{O(1)} Z^2/|\BP| .
\end{equation}
Indeed, every $n$ has $O_\nu(1)$ prime factors in $\BP$.
There are $O(Z^2)$ characters of the specified conductors
modulo $q$, and for the congruence we can count divisors
of $a_2 mn-a_1$. We record the uniform moment bound
needed here and below. For fixed $b,h\ge0$,
\begin{equation}\label{eq:divmom}
 \sum_{m\asymp M,\,n\asymp N}
              \tau(mn)^b\tau(|a_2mn-a_1|)^h
                     \ll MN\LL^{O_{b,h}(1)} .
\end{equation}
To see this group by $w=mn$, use Cauchy's inequality
and the usual fixed divisor moments. For the shifted
moment, every $j\le x^2$ satisfies
$\tau(j)^r\ll_r\sum_{d\mid j,\,d\le\sqrt x}\tau(d)^{9r}$
for fixed $r>0$. Remove the at most eight prime factors
exceeding $x^{1/4}$, counted with multiplicity, and
form blocks from the others, closing a block as soon as
its product exceeds $x^{1/4}$. There are at most nine
blocks, each of size at most $\sqrt x$. The block with
most divisors suffices, by submultiplicativity.
Use the empty block of product one if necessary.
For $d\mid a_2w-a_1$ we have $(d,a_2)=1$ and hence
$O(x/d)$ choices of $w\asymp x$ when $d\le\sqrt x$.
This proves \eqref{eq:divmom} since
$1\le|a_2w-a_1|\le x^2$. The divisor moments used here
also follow by dominating a fixed power of $\tau$ by a
fixed higher divisor function.

For $d=qe$ and a unit $b\bmod d$ put
\[
  A_d(b)=\sum_{\substack{n\sim N_1\\ n\equiv b\bmod d}}\alpha_n,
  \qquad B_d(b)=\sum_{n\sim N_1}\alpha_n\Pi_Z(n;d,b).
\]
For $(m,q)=1$,
\begin{align}
  \sum_{\substack{b\bmod qe\\(b,qe)=1\\mb\equiv\Aq\bmod q}}
         (A_d(b)-B_d(b))
    =\sum_{\substack{n\sim N_1\\(n,e)=1}}\alpha_n
        \left(\ind_{mn\equiv\Aq\bmod q}-\Pi_Z(mn;q,\Aq)\right).
                                            \label{eq:projection}
\end{align}
Every unit class modulo $q$ has $\ph(qe)/\ph(q)\le e$
unit lifts. In the sum on a fibre only the characters
factoring through $q$ survive, and their conductors
are unchanged. This works also for $e\mid q$.
In our choice $e=1$ or $e>Z$, so every character
retained in $B_d$ factors through $q$. On the specified
fibre the term $\Pi_Z(n;d,b)$ for $(n,e)=1$ is simply
$\ph(q)\Pi_Z(mn;q,\Aq)/\ph(qe)$, as in the proof
of \cite[Proposition 5.1, p.~15]{PSmooth}.

Take smooth nonnegative majorants $\psi,\psi_0$ of
$[1,2]$ supported in $[1/2,3]$ as in
\cite[Section 6]{MayI}, with
$\|\psi^{(j)}\|_\infty\ll C^j(j!)^2$ for a constant $C$.
Cauchy's inequality over $e,q,m,b$ in
\eqref{eq:projection} gives
\begin{align}
   |S|^2&\ll x^{2-2\nu}+MQ\LL^{O(1)}\,\mathcal D, \label{eq:cs}\\
   \mathcal D&=
     \sum_{e\in\BP}\sum_{(q,a_1a_2)=1}\psi_0(q/Q)
       \St_{b\bmod d}|A_d(b)-B_d(b)|^2
       \sum_{m\equiv\Aq\bar b\bmod q}\psi(m/M).
                                         \label{eq:moment}
\end{align}
The square of \eqref{eq:insert} is
$\ll x^{2+4\kappa-4\nu}\LL^{O(1)}$, covered by the
first term. The first Cauchy factor divided
by $|\BP|^2$ is $\ll MQ\LL^{O(1)}E/|\BP|$.
Write $\xc=MN^2/Q$. To prove \eqref{eq:projected} it
suffices to show
\begin{equation}\label{eq:target}
       \mathcal D\ll \xc\LL^{O(1)}(Z^{-1}+Q/N).
\end{equation}

\subsect{The zero frequency}
Subtract $M\widehat\psi(0)/q$ from the innermost sum
in \eqref{eq:moment}, with
$\widehat\psi(t)=\int\psi(y)\e(-ty)\dd y$.
Each $d\le6 QE$ has $O_\nu(1)$ representations as
$qe$ in our sum. Thus the contribution from this
constant is bounded by
\begin{align}
  &\ll \frac M Q\sum_{d\le6 QE}\frac{1}{\ph(d)}
      \sum_{\substack{\chi\bmod d\\\cond(\chi)>Z}}
                    \left|\sum_{n\sim N_1}\alpha_n\chi(n)\right|^2
       \ll \xc\LL^{O(1)}(Z^{-1}+QE/N). \label{eq:zero}
\end{align}
The first step uses orthogonality. For the second,
write $d=fj$ with $f$ the primitive conductor. At
fixed $j$ and $f\sim U$, $U\gg Z$, the multiplicative
large sieve \cite[Theorem 7.13]{IK} applied to
$\alpha_n\ind_{(n,j)=1}$ costs
$\ll(N+U^2)N\LL^{O(1)}$ before the factor
$1/\ph(fj)\ll\LL/(Uj)$. Sum over dyads $U\ll QE/j$
and then over $j$. This gives \eqref{eq:zero},
which is admissible by \eqref{eq:aux}.

\section{Nonzero frequencies and common divisors}\label{sec:reduction}

For $(b,q)=1$ write
\begin{align}
  \mathcal R_q(b)
    &=\sum_{m\equiv\Aq\bar b\bmod q}\psi(m/M)-\frac M q\widehat\psi(0)
        \notag\\
    &=\frac M q\sum_{1\le |h|\le H_0}
       \widehat\psi(hM/q)\,\e_q(a_1h\overline{a_2b})+O(x^{-100}),
       \qquad H_0=3(Q/M)\LL^5.                         \label{eq:R}
\end{align}
The second line is Poisson summation with the
truncation of \cite[Lemma 13.4]{MayI}, which follows
by integrating by parts $\lfloor\LL\rfloor$ times.
We will use the first line to discard certain pairs
before applying the second.

\subsect{Terms involving the projection}
In the term $|B_d|^2$ of \eqref{eq:moment} there are
$O(Z^4)$ pairs of characters, each with a coefficient
$\ll N^2\LL^{O(1)}/(QE)^2$. Their product, with one
conjugated, has conductor at most $Z^2$.
Since $\mathcal R_q(b)$ depends just on $b\bmod q$, we
may assume the product factors through $q$. There are
$O(E)$ lifts. For the principal character, summing
$\mathcal R_q$ over the units modulo $q$ costs
$O(\tau(q))$ by M\"obius inversion on $m$. For a
nonprincipal character of conductor $f$ change $b$
to $\Aq\bar m$ and use the incomplete character bound
$O(f\tau(q))$ on the smooth sum. This follows by removing
coprimality to $q$ by inclusion-exclusion and counting
complete periods of the primitive character. Thus the
cost in $\mathcal D$ is
$\ll Z^6 N^2\LL^{O(1)}/Q$, acceptable since $M$ has
the lower bound in \eqref{eq:sizebound}.

For $A_d\overline{B_d}$ fix the primitive character
of conductor $f\le Z$ and the indices $n_1,n_2\sim N_1$
from the two coefficients. Its values are fixed
weights after imposing $(n_1 n_2,qe)=1$ and
$f/(f,e)\mid q$. Use the second line of \eqref{eq:R}
and reciprocity
\begin{equation}\label{eq:recip}
 \e_q(a_1 h\overline{a_2 n_1})
       =\e_{a_2 n_1}(-a_1h\bar q)
                     +O(|a_1|\LL^5/x).
\end{equation}
The error divided by $\xc$ is
$\preccurlyeq Z^2|a_1| H_0/x$.

We detail the completion as in \cite[Lemma 18.3]{MayI}.
Use
\[
    \frac1{\ph(qe)}
     =\frac1{q\ph(e)}
         \sum_{\substack{b\mid q\\(b,e)=1}}\frac{\mu^2(b)}{\ph(b)}
\]
and remove $(q,a_1 n_2)=1$ by M\"obius inversion.
The variable $q$ runs over multiples of the least
common multiple of $b$, a divisor of $|a_1|n_2$ and
$f/(f,e)$. Call this step $d'$ and put $q=d't$.
Keep $(q,a_2 n_1)=1$. The sum of the moduli of the
coefficients of the two expansions, apart from
$1/(q\ph(e))$, is $\preccurlyeq1$.
On any resulting interval with $d't\asymp Q$,
\[
  \sum_{(t,a_2 n_1)=1}
       \e_{a_2 n_1}(-a_1h\overline{d'}\bar t)
  \preccurlyeq |a_1a_2|
       \left(\sqrt{N(h,n_1)}+\frac QN(h,n_1)\right).
\]
Indeed full periods give Ramanujan sums and the remainder
is bounded by completion and the Weil bound, using
$(a_1 h,a_2n_1)\le|a_1a_2|(h,n_1)$.
Partial summation of the smooth factors including
$q^{-2}$ costs $O(Q^{-2})$ by rapid decay.
Use $\sum_{n_1\sim N_1}(h,n_1)\ll N\tau(|h|)$
and $\sum_{e\in\BP}1/\ph(e)\preccurlyeq1$.
For both cross terms the resulting cost relative to
$\xc$ is
\[
 \preccurlyeq Z^2|a_1a_2|\,\frac{H_0}Q
                          \left(\sqrt N+\frac QN\right)
 \preccurlyeq x^{3\kappa}\left(\frac{N^{3/2}}x+\frac Qx\right).
\]
This saves a fixed power since
$N^{3/2}\le x^{27/28+o(1)}$.

\subsect{Pairs in the same class}
There remains $|A_d|^2$. Open this square with
$n_1,n_2\sim N_1$, $n_1\equiv n_2\bmod qe$,
$(n_1 n_2,qe)=1$. We first give a positive measure
dominating the weights from $\psi_0\mathcal R_q(n_1)$,
up to a constant. For $e\in\BP$ and $q\asymp Q$ on
the given support it has weight
\begin{equation}\label{eq:measure}
     \sum_{M/2\le m\le 3M}\ind_{q\mid a_2 m n_1-a_1}+M/Q
\end{equation}
on the indicated pairs. This is symmetric in $n_1,n_2$.
Its integral against $\tau(n_1 n_2)^b$ is
$\ll_b\xc\LL^{O_b(1)}$ for each fixed $b\ge0$. Indeed,
by symmetry we can replace the weight by $\tau(n_1)^{2b}$.
There are $O(N/(QE))$ choices for $n_2$ by \eqref{eq:aux}.
Sum $q$ by the divisor bound for the congruence term and
use \eqref{eq:divmom}. The $M/Q$ term is immediate.

Let $T_0=x^{\xi_0}$ and $t=(n_1,n_2)$. The events
\[
             |n_1-n_2|\le N/T_0,\qquad t>T_0
\]
together cost
$\ll\xc\LL^{O(1)}(1/T_0+QE/N)$, including the original
divisor-bounded coefficients. Both events are symmetric,
so we can again put the whole divisor weight on $n_1$.
For the first replace the bound for the number of $n_2$
by $O(N/(QET_0)+1)$. For the second sum over divisors
$t>T_0$ of $n_1$. Each is coprime to $qe$, so at most
$O(N/(QET_0)+1)$ multiples are available. The extra
factor $\tau(n_1)$ is harmless. In particular we need
no additional square root on $QE/N$.

Write
\begin{equation}\label{eq:small}
  n_1=t b c,\qquad n_2=t n,\qquad
  b=\prod_{p\mid a_2 t}p^{v_p(n_1/t)},\qquad D_*=a_2 t b.
\end{equation}
Then $(c,D_*)=1$ and $(bc,n)=1$. Discard $b>T_0$.
In that case $n_1$ has a squarefull divisor exceeding
$T_0/a_2$. In fact each prime appearing just once in $b$
that divides $t$ can be doubled from $t$, and the other
primes appearing once have product at most $a_2$.
Squarefull numbers are products of a square and a cube,
so their counting function is $O(\sqrt y)$ up to $y$.
Summing their reciprocals above $T_0/a_2$ shows that
there are $O(N\sqrt{a_2/T_0})$ possible $n_1$.
Applying Cauchy's inequality on $m,n_1$ to the divisor
moment and then to reinsert the weights in
\eqref{eq:measure} bounds the cost by
$\ll \xc\LL^{O(1)}(a_2/T_0)^{1/8}$. This saves a fixed
power for $\kappa$ small in terms of $\xi_0$.

For the remaining pairs use \eqref{eq:R} and
\eqref{eq:recip}. The reciprocity error divided by $\xc$
is $\preccurlyeq |a_1|H_0/x$ since $qe\mid n_1-n_2\ne0$
gives $\preccurlyeq1$ choices of $q,e$ per pair.
In particular
\begin{equation}\label{eq:coprimeE}
          D_*\le x^{2\xi_0+\kappa}<x^{2\nu},\qquad (e,D_*)=1 .
\end{equation}

\section{A single class in the presence of a common divisor}\label{sec:lifting}

For comparison, \cite[(8.3)]{PSmooth} extracts parts
of both indices and their difference at the common
primes. Here we extracted the extra part $b$ from the
first index only. The second modulus in \eqref{eq:recip}
is now $D_*c$.
We need a progression for $k$ whose residue is proportional
to $c$, so that Poisson summation in $k$ leaves a
Kloosterman sum of modulus $c$. The extra factor $D_*$
can be kept by fixing a quotient modulo $D_*$ before
the next application of Cauchy's inequality.

\subsect{Fixing the quotient}
Use M\"obius inversion on $(q,a_1)=1$ with $d_0\mid |a_1|$
and $d_0\mid q$. Write
\[
 q=d_0 q_0,\qquad bc-n=\sigma q_0 r e,\qquad
                   d_0\mid r,\quad r>0,\quad \sigma=\pm1 .
\]
This change of variables uses $(q e,t)=1$ and the
nonzero difference. Since $(bc,n)=1$, we have
$(bc n,q r e)=1$. We require $(q,D_*)=1$, including
the original restriction $(q,a_2)=1$.
Fix $(d_0,D_*)=1$, and two unit classes
\[
     c_1\equiv c\bmod D_*,\qquad
     \lambda_0\equiv q_0\bar c\bmod D_* .
\]
Writing $a'=\sigma a_1/d_0$, the phase is
\begin{equation}\label{eq:twophases}
 \e_{D_*c}(-a_1h\bar q)
     =\e_{D_*}(-a_1 h\overline{d_0\lambda_0 c_1^2})\,
              \e_c(a' h r e\overline{D_* n}).
\end{equation}
This follows from $q_0 re\equiv-\sigma n\bmod c$
and the Chinese remainder theorem. The first
factor is now a weight of $h$. Unit classes at modulus
one have the usual one-element convention.

Open the coefficient at $tn$. If its first factor
has greatest common divisor $t_1$ with $t$, put
$t_2=t/t_1$. The original indices are $t_1 k,t_2 l$
with $kl=n$ and $(k,t_2)=1$. There is no coprimality
condition between $t_1$ and $t_2$. Write
\[
        K'=K/t_1,\qquad L'=L/t_2,\qquad N_c=N_1/(tb).
\]
Fix the divisors $t_1,t_2$. For the chosen sign and
gap, the relation defining $\lambda_0$, including
integrality of $q_0$, is equivalent to
\begin{equation}\label{eq:homogeneous}
            kl\equiv (b-\sigma\lambda_0 r e)c\bmod r e D_* .
\end{equation}
We will use this equivalence only before enlarging the
domain of the square.

Let $D_1$ be the part of $D_*$ supported on primes
of $r$ and put $D_2=D_*/D_1$. Fix $D_1,D_2$, a
class $r_2$ of $r\bmod D_2$, and a class
$\kappa_0\equiv k\bar c\bmod D_2$. This last class
need not be a unit. We have $(D_2,re)=1$ by
\eqref{eq:coprimeE}, $(b,re)=1$, and $(l,re)=1$.
Then \eqref{eq:homogeneous} is equivalent, with that
choice of $\kappa_0$, to
\begin{equation}\label{eq:splitclass}
 \begin{split}
   k&\equiv c(b-\sigma\lambda_0re)\bar l\bmod reD_1,\\
   \kappa_0 l&\equiv b-\sigma\lambda_0 r_2 e\bmod D_2.
 \end{split}
\end{equation}
The first class is a unit since all primes of $D_1$
divide $r$. The second test is now on $e,l$ alone.
We will absorb it into the inner weights.

\subsect{Separating intervals and applying Cauchy's inequality}
Choose dyads for $r,|h|$ and separate the signs, allowing
the sign of $h$ to be absorbed into $a'$.
Thus
\begin{equation}\label{eq:HR}
       RE\ll |a_1|N/Q,\qquad R,H\ge1/2,\qquad
       H\ll F\LL^5.
\end{equation}
We describe the separation explicitly because dependence
of the inner weights on $r$ would affect the large sieve.

For fixed $r,c$ separate the smooth weight
\[
    (Q/q)\psi_0(q/Q)\widehat\psi(\pm hM/q),
            \qquad q=d_0|bc-n|/(re),
\]
in $n,e,h$. Use the coordinates $n/(N/t),e/E,h/H$.
Each mixed derivative of order at most one in each
variable costs $x^{O(\xi_0)}$, by the gap
$|bc-n|>N/(tT_0)$ and rapid decay.
One may multiply by a smooth cutoff equal to one beyond
the gap and zero within half the gap when taking the
derivatives, keeping the sharp gap as an interval test.
By the fundamental theorem of calculus this gives a sum
of integrals of initial interval tests with coefficients
depending on $r,c$ bounded by $x^{O(\xi_0)}$. The ranges
of integration are fixed scaled boxes. For each integrand
the thresholds on $h,e$ are common to all $c,r,k$.

At given $c,r,k$ the remaining tests on $n$, including
the gap and sign, give an interval in $l$. Expand it on
an integer period of size $\asymp L'+1$ greater than $4L'$.
The normalized coefficients at frequencies $j$ in
a centered period are $O(1/(1+|j|))$ uniformly in
the endpoints. Sum this majorant outside and keep the
common exponential in the $l$-weight.

In the estimates that follow write $\preccurlyeq_{\xi_0}$
for $\preccurlyeq$ with an extra factor $x^{O(\xi_0)}$.
It is used only for terms on which we seek a saving
independent of $\xi_0$. Apply Cauchy's inequality on
$c,k,r$ with $\sum 1/r\ll NK$. In the sum of squares
drop $c\equiv c_1\bmod D_*$ by positivity, keeping
$(c,D_*)=1$. The first factor in \eqref{eq:twophases}
retains the previously fixed $c_1$. Keep
$k\equiv\kappa_0 c\bmod D_2$ and $(k,c)=1$.
Drop other restrictions on $k$ alone, including
$(k,t_2)=1$ and $(k,b)=1$, by positivity. With $r$ still restricted
as above, the sum of squares is bounded by
\begin{align}
  \BA=\sum_r r\sum_{\substack{c\sim N_c\\(c,rD_*)=1}}
   \sum_{\substack{k\sim K'\\ (k,c)=1\\
                      k\equiv\kappa_0 c\bmod D_2}}
 \left|\sum_{\substack{e\in\BP\\(e,c)=1}}
   \sum_{\substack{l\sim L',\ (l,cre)=1\\
      k\equiv c(b-\sigma\lambda_0re)\bar l\bmod reD_1}}
   \sum_{h\sim H}
   b_{e,l,h}\,\e_c(a' h r e\overline{D_*kl})\right|^2 .
                                                    \label{eq:B}
\end{align}
Here $|b_{e,l,h}|\le1$ after extraction of divisor
bounds. These weights may contain $(l,b)=1$ and the
second test of \eqref{eq:splitclass}. They are
independent of $c,r,k$. The congruence in the sum
enforces $(k,re)=1$ automatically.

There are only $x^{O(\xi_0)}$ choices of the small
integers and classes fixed above, including $t,b$,
the divisors and the residues. Consequently the part
of $\mathcal D$ under consideration is bounded by
\begin{equation}\label{eq:aftercs}
     \preccurlyeq_{\xi_0}\frac{M\sqrt{NK}}{Q}\sup\sqrt{\BA}.
\end{equation}
As $\sqrt{NK}\sqrt{K^2 L^3}=N^2$, it suffices to
obtain a power saving over $K^2L^3$ independent of
$\xi_0$ up to the stated losses.

\section{Completing the sum over one factor}\label{sec:completion}

We will use \eqref{eq:aux} and \eqref{eq:HR} in the form
\begin{equation}\label{eq:margins}
  \frac{RE}L,\ \frac HL\preccurlyeq_{\xi_0} x^{-\eps},\qquad
  \frac{HR}L\preccurlyeq_{\xi_0} x^{-\nu},\qquad
  HRE\preccurlyeq_{\xi_0} N^2/x.
\end{equation}
Indeed, $K/Q\le x^{-\eps}\LL^{2B}$, $QK/x\le x^{-\eps}$
and $HR/L\preccurlyeq_{\xi_0} NK/(xE)$. We also have
$RE^2\preccurlyeq_{\xi_0} (N/Q)^2\ll N$ up to the
indicated losses. We work with $K',L',N_c$ in place
of $K,L,N$ in the actual sums. In bounds with
$\preccurlyeq_{\xi_0}$ one may use either set of sizes
since their ratios and reciprocals are $x^{O(\xi_0)}$.

Insert nonnegative fixed smooth majorants of the dyads
of $k,c$ in \eqref{eq:B}, written $f(k/K')$ and
$f_0(c/N_c)$, supported in $[1/2,3]$. This is an upper
bound by positivity. When the square is opened denote
its two copies by $e,l,h$ and $e',l',h'$. Put
\begin{align*}
 z&=(e,e'),& e&=z A,& e'&=z B,& W&=rzAB,\\
 g&=(l,l'),& l&=g u,& l'&=g v,& P&=guvAB,\\
 m&=a'(Ahv-Bh'u).
\end{align*}
In this part $A,B$ denote the two coprime squarefree
factors, as in Theorem~\ref{th:sieve}. In each copy
the congruence and coprimality conditions imply
$(klc,re)=1$ or $(kl'c,re')=1$, respectively.
Consequently $(l,re)=(l',re')=1$ are required.
We keep these restrictions throughout.

\subsect{Two congruences}
We adapt the combination of progressions in
\cite[Lemma 9.1]{PSmooth} to the classes in
\eqref{eq:splitclass}. The moduli $reD_1,re'D_1$ have greatest common
divisor $rzD_1$ and least common multiple $WD_1$.
Compatibility requires
\[
  (b-\sigma\lambda_0 re)\bar l\equiv
  (b-\sigma\lambda_0 re')\overline{l'}\pmod{rzD_1}.
\]
It is independent of $c$. Reducing modulo $rz$ and
using $(b,rz)=1$ gives $rz\mid l-l'$, hence $rz\mid u-v$.
Keep the full compatibility condition. If it holds,
the two classes and the class $\kappa_0\bmod D_2$,
after division by $c$, give a unique class
$\mu_0\bmod WD_*$ since $(D_2,WD_1)=1$.
For $c,k$ the remaining conditions are
\[
       (c,PD_*rz)=1,\qquad (k,c)=1,\qquad
                           k\equiv c\mu_0\bmod WD_* .
\]
The class $\mu_0$ need not be a unit modulo $D_2$.
There is no requirement that $r$ be coprime to $ee'$.
The phase is $\e_c(mW\overline{D_*Pk})$ by the identity
\[
          \frac{h r e}{l}-\frac{h' r e'}{l'}
                  =\frac{W}{P}(Ahv-Bh'u).
\]

If $m=0$ we have $he l'=h'e'l$. There are
$\preccurlyeq_{\xi_0} HEL$ choices of the two triples by
factoring the integer on one side. For each $k,r$ retain just
the first congruence modulo $re$, where the class
after division by $c$ is a unit. Thus there are
$O(1+N_c/(rE))$ choices for $c$. By \eqref{eq:HR}
and $N_c\gg N x^{-2\xi_0}$ this is $O(N/(rE))$.
The total cost
including the weight $r$ is $\preccurlyeq_{\xi_0} RNKHL$.
Dividing by $K^2L^3$ gives $\preccurlyeq_{\xi_0} RH/L$, as
required by \eqref{eq:margins}.

\subsect{Poisson summation}
Suppose $m\ne0$. Put $P'=D_*^2 P$. The residue classes of $k$ modulo
$cWD_*$ have the form $c\mu_0+WD_*y$, with $y$ a unit
modulo $c$. Poisson summation, including the weight $r$,
gives
\begin{equation}\label{eq:poisson}
 \frac{rK'}{cWD_*}
   \sum_{j\in\mathbb Z}\widehat f(jK'/(cWD_*))
      \e_{WD_*}(j\mu_0)S(m\overline{P'},j;c).
\end{equation}
The first phase becomes $\e_c(m\overline{P'}\bar y)$
and the added phase is $\e_{WD_*}(j\mu_0)\e_c(jy)$.
One factor $D_*$ in $P'$ comes from \eqref{eq:twophases}
and the other from the progression. The outside factor
is $\preccurlyeq_{\xi_0} z/(LE^2)$.

At $j=0$ the Ramanujan sum has modulus at most $(m,c)$,
whose sum on the $c$-interval is $\preccurlyeq_{\xi_0} N$ for
each $m\ne0$. Thus the cost per tuple is
$\preccurlyeq_{\xi_0} Kz/E^2$. If $l\ne l'$, fix $l,l'$ and
use $rz\mid l-l'$ to count $r,z$ at cost
$\preccurlyeq1$. For each $z$ there are $O((E/z)^2)$
choices of $A,B$. With $h,h'$ included this gives
$\preccurlyeq_{\xi_0} K L^2 H^2$. For $l=l'$, sum over $z$,
using $\sum_{z\le 2E}1/z\ll\log(2E+2)$, to obtain
$\preccurlyeq_{\xi_0} KRLH^2$. The total divided by $K^2L^3$
is $\preccurlyeq_{\xi_0} H^2/N\preccurlyeq_{\xi_0} Q^2N/x^2
\le x^{-1/14+o(1)}$.

\subsect{The remaining sums}
Split by signs and take $|m|\sim U$, $|j|\sim J$.
We have
\begin{equation}\label{eq:UJ}
       U\preccurlyeq_{\xi_0} \frac{HEL}{gz},\qquad
       J\preccurlyeq_{\xi_0} LR E^2/z,\qquad
       \frac{UJ}{N_c^2P'}\preccurlyeq_{\xi_0}\frac{HRE}{N^2}
                   \preccurlyeq_{\xi_0} x^{-1}.
\end{equation}
The upper cutoff on $J$ comes from rapid decay
for $J\gg x^{\xi_0} N_c W D_*/K'$, with arbitrary
power savings beyond. Take $\xi_0$ sufficiently small
that $UJ\le N_c^2P'$.

Remove $(c,rz)=1$ by M\"obius inversion while retaining
$(c,P')=1$. This gives $s\mid rz$, $(s,P')=1$, $s\mid c$.
Set $\QQ=sP'$. The sum over $c$ and the two positive
frequencies now has the form \eqref{eq:kernel}, with
$\omega_0=\pm\mu_0/(WD_*)$ and
\begin{equation}\label{eq:dm}
        d_m=\sum_{a''(Ahv-Bh'u)=m}
                       b_{e,l,h}\overline{b_{e',l',h'}} ,
                     \qquad a''=\pm a' .
\end{equation}
The sign adjustment uses $S(-m,j;c)=S(m,-j;c)$.
The coefficient extracted before \eqref{eq:kernel}
is $\preccurlyeq_{\xi_0} z/(LE^2)$. Indeed, absorb $N_c/c$,
$f_0(c/N_c)$ and $\widehat f(\pm jK'/(cWD_*))$ in
$\Phi$, inserting smooth cutoffs equal to one on the
other two dyads. Derivatives are uniformly bounded
by rapid decay, including when $J/(LW)$ is large.
After also taking out $C_*$ from
\eqref{eq:kernelbound} the common cost is
\begin{equation}\label{eq:outside}
       \preccurlyeq_{\xi_0}\frac z{LE^2} N_c\sqrt{P'}
                      \preccurlyeq_{\xi_0}\frac N{E\sqrt g}.
\end{equation}

\section{Averaging the nonzero frequencies}\label{sec:average}

Use Lemma~\ref{lem:kernel} with $N_c,P',WD_*$ in place
of $N_1,P,W$. As before $C_*=N_c\sqrt{P'}$ and
$X_*=C_*/\sqrt{UJ}$. The powers of $D_*$ and $|a'|$
are absorbed in $x^{O(\xi_0)}$, including the explicit
cost in Theorem~\ref{th:sieve}. For all the sums of
Section~\ref{sec:completion},
\begin{equation}\label{eq:norms}
 \frac U{\QQ}\preccurlyeq_{\xi_0}\frac HL,\qquad
 \frac J{\QQ}\preccurlyeq_{\xi_0}\frac{Rgz}{L},\qquad
 \norm d_2\preccurlyeq_{\xi_0} H\left(1+\frac{Hgz}{LE}\right)^{1/2}.
\end{equation}
The norm bound follows from $(Av,Bu)=1$ as in
Section~\ref{sec:sieve}. In applying
Lemma~\ref{lem:kernel}, a choice $Y_1\ge1$ for the
first coefficient sum leaves a residual factor bounded by
\begin{equation}\label{eq:resid}
       \left(1+\frac{X_*^2}{Y_1Y_2}\right)^{\gamma/2}
 \quad\text{since}\quad
      X_*^{2\theta_f}
          \le (Y_1Y_2)^{\theta_f}
                  \left(1+\frac{X_*^2}{Y_1Y_2}\right)^{\gamma/2}.
\end{equation}
In every use the resulting factor $(1+|\xi|)^\gamma$
is absorbed by the integral $\mathcal I$.
Whenever $LW/J$ occurs inside this bound, we use
\begin{equation}\label{eq:J}
      \sqrt J(1+LW/J)^{\gamma/2}\preccurlyeq_{\xi_0}\sqrt{LW}
\end{equation}
on the range in \eqref{eq:UJ}, by monotonicity in $J$.

\subsect{Equal indices}
If $l=l'$, then $g=l\sim L'$ and $u=v=1$.
Use $Y_1=\max(1,\QQ/U)$ and \eqref{eq:firstsieve}.
The ratio satisfies
\[
 \frac{X_*^2}{Y_1Y_2}
      \le\frac{N_c^2 WD_*}{JP'}(1+|\xi|)^2
      \preccurlyeq_{\xi_0} \frac{K^2 z^2}{E^2}\frac{LW}{J}(1+|\xi|)^2 .
\]
Apply Cauchy's inequality over the exceptional spectrum
at this level. Using \eqref{eq:second}, \eqref{eq:norms},
\eqref{eq:J} and $z\le 2E$, the bound including
\eqref{eq:outside}, for either spectral contribution
at fixed $r,l,z,A,B,s$, is
\[
   \preccurlyeq_{\xi_0} \frac N{E\sqrt L}\,
      H^{3/2}\sqrt{LR E^2/z}\,\sqrt{R z}\,(1+K)^\gamma
      =NR H^{3/2}(1+K)^\gamma .
\]
There are $\preccurlyeq_{\xi_0} RL E^2/z^2$ choices for
each $z$. Summation and division by $K^2L^3$ give
\begin{align*}
 &\preccurlyeq_{\xi_0}
    \frac{(RE)^2H^{3/2}}{KL}(1+K)^\gamma
 \preccurlyeq_{\xi_0}
   \frac{N^{5/2}}{Q^{1/2}x^{3/2}}x^{\gamma/2}
 \le x^{-1/7+7/64+o(1)} ,
\end{align*}
using $K\le x^{1-\eps}/Q$ and \eqref{eq:sizebound}.

\subsect{Distinct indices}
Fix $z,A,B,g$. With $T=L'/g$, the remaining tuples
$\tup=(u,v,r,s)$ satisfy \eqref{eq:triples}, with the multiplier $g$ of that theorem
replaced by $gD_*^2$, since $rz\mid u-v$ and $s\mid rz$. There are
$\preccurlyeq_{\xi_0} T^2$ tuples. Any one triple $(u,v,s)$
occurs $\preccurlyeq_{\xi_0}1$ times by the divisor bound for
$u-v\ne0$. Let
\begin{equation}\label{eq:choices}
 \V=1+\frac{H^2}{LE},\qquad
 \W=1+\frac{H^2K^2}{\V L^3 E^2},\qquad
 Y_1=\max\left(1,\frac{K^2L}{U g^3 z^2\W}\right).
\end{equation}
In particular the first weight $Y_1$ is common to all
these tuples.

For fixed $\zeta,\xi$ in \eqref{eq:kernelbound} we claim
\begin{align}
  \sum_{\tup}\sum_{f(\QQ)}^{\rm exc}
         Y_1^{2\theta_f}|A_f(\zeta)|^2
       &\preccurlyeq_{\xi_0} T^2 H^2\,g z\V, \label{eq:AA}\\
  \sum_{\tup}\sum_{f(\QQ)}^{\rm exc}
          Y_2^{2\theta_f}|B_f(\xi)|^2
       &\preccurlyeq_{\xi_0} T^2 J g . \label{eq:BB}
\end{align}
Indeed \eqref{eq:BB} follows from \eqref{eq:second} and
$Rz\preccurlyeq_{\xi_0} RE\preccurlyeq_{\xi_0} L$ in \eqref{eq:norms}. For
\eqref{eq:AA}, at $Y_1=1$ use Lemma H of
\cite{PSieve} and \eqref{eq:norms}. At $Y_1>1$
use Theorem~\ref{th:sieve}. The factors in
\eqref{eq:dm} are separate functions of $u$ and $v$
at fixed $h,h'$ and independent of $r,s$.
Use the joint weight $1$ on $h,h'\sim H$, of squared
norm $O(H^2)$. All further restrictions on the triples
can be dropped by positivity after allowing for the
multiplicity in $r$. We have
\[
  \frac U{gABT^2}\preccurlyeq_{\xi_0}\frac HL,\quad
  \frac H{T\max(A,B)}\preccurlyeq_{\xi_0}\frac{gH}L,\quad
  \frac{H^2}{T\sqrt{AB}}+\frac{H^2 UY_1}{T^4 AB}
    \preccurlyeq_{\xi_0} \frac{gz H^2}{LE}
           +\frac{gH^2K^2}{L^3E^2\W}\preccurlyeq_{\xi_0} gz\V.
\]
This proves \eqref{eq:AA}.

Now
\[
     \frac{X_*^2}{Y_1Y_2}
       \preccurlyeq_{\xi_0} g^3 z^2\W\,\frac{LW}{J}(1+|\xi|)^2 .
\]
Apply \eqref{eq:resid} before Cauchy's inequality
on $(\tup,f)$ and use \eqref{eq:AA} and
\eqref{eq:BB}. Integrating with \eqref{eq:J},
we obtain for these $z,A,B,g$, with
\eqref{eq:outside} included, a bound of
\begin{equation}\label{eq:raw}
 \preccurlyeq_{\xi_0}
    \frac N{E\sqrt g}T^2 H \sqrt{LR E^2/z}\,
                  g\sqrt{z\V}\,(g^3z^2\W)^{\gamma/2}.
\end{equation}
This covers the regular spectrum as well,
by \eqref{eq:norms}.

\begin{proof}[Conclusion of Theorem~\ref{th:general}]
Multiply \eqref{eq:raw} by $O((E/z)^2)$ for the choices
of $A,B$ and divide by $K^2 L^3$. The result is
\[
         \preccurlyeq_{\xi_0}
   \frac{H\sqrt{LR}E^2}{K}\sqrt\V\,\W^{\gamma/2}
                       g^{-3/2+3\gamma/2} z^{-2+\gamma}.
\]
The exponents of $g,z$ are $-75/64,-57/32$. Sum both
series and the dyads of the other variables.
After squaring the resulting bound and using
$RE\preccurlyeq_{\xi_0} N/Q$, $H\preccurlyeq_{\xi_0} F$, it remains to save a
fixed power in
\[
     \frac{QNL^3 E^3}{x^2}
       \left(1+\frac{F^2}{LE}\right)^{1-\gamma}
       \left(1+\frac{F^2}{LE}+\frac{F^2K^2}{L^3 E^2}\right)^\gamma .
\]
Indeed $\V\W^\gamma$ is increasing in $H$. Since
$D\le E\le x^{2\nu}D$, the display is at most $x^{6\nu}$
times the left side of \eqref{eq:test}. We have $6\nu<\eps$.

To check the choice of constants, the savings in
$\BA/(K^2L^3)$ before the $x^{O(\xi_0)+o(1)}$ losses
are at least
\[
   \min\left(\nu,\frac1{14},\frac17-\frac7{64},
                                      \frac{\eps-6\nu}{2}\right)
\]
in the exponent, by the zero frequencies, the equal
indices and the last bound. All losses in
\eqref{eq:aftercs} and the spectral calculation are
fixed powers of the small variables, of $T_0$, and of
the truncation factor $x^{\xi_0}$. Choose $\xi_0$
sufficiently small to retain a fixed saving even after
\eqref{eq:aftercs}. This bounds the remaining part of
$\mathcal D$. In Section~\ref{sec:reduction} the saving
$(a_2/T_0)^{1/8}$ is at most $x^{-\xi_0/16}$. We can
now take $\kappa$ so small that all the power-saving
errors in $\mathcal D/\xc$ are $O(x^{-\kappa})$.
The remaining terms are those of \eqref{eq:zero} and
the near and common-divisor contributions
$O(\LL^{O(1)} QE/N)$. By \eqref{eq:aux} these give
\eqref{eq:target}. Finally \eqref{eq:cs} proves
\eqref{eq:projected}.
\end{proof}

\section{A shorter interval of exponents for four factors}\label{sec:profiles}

We now turn to the primes. We use the fixed-exponent
part of \cite{Profiles}. We state the selection result
needed from that paper and give the changes to both
weights. Throughout this application
$0<\eps<\delta\le1/106$ are fixed. Write $f\simeq g$ if,
for every $A>0$ and uniformly in $x<y\le2x$,
\begin{equation}\label{eq:negligible}
 \sum_{\substack{q\le x^{1/2+\delta-\eps}\\(q,a)=1}}
 \left|\sum_{x<n\le y}(f-g)(n)
    \left(\ind_{n\equiv a\bmod q}
          -\frac{\ind_{(n,q)=1}}{\ph(q)}\right)\right|
                  \ll_{a,A,\delta,\eps} x\LL^{-A}.
\end{equation}
Set
\begin{equation}\label{eq:thresholds}
 \alpha=\frac16-\frac43\delta,\qquad
 \rho_0=\frac47-\delta^2,\qquad
 \rho=\frac35-\frac25\delta,\qquad
 C=[x^{1/2-\delta},x^{1/2+\delta}].
\end{equation}
From now on $P$ denotes the prime indicator,
$P^-(n)$ is the least prime divisor for $n>1$,
$P^-(1)=\infty$,
$H(n)=\ind_{n>1}\ind_{P^-(n)>x^\alpha}$ and
$P_C=\ind_C P$, $H_C=\ind_C H$. We use $*$ for
Dirichlet convolution.

Call a decomposition of a list of factors into two
nonempty sublists central if the product on each side
belongs to $C$. A central pair is a set of two indices
giving such a decomposition with its complement.
Use $A_1\ge A_2\ge\cdots$ for the decreasing sequence
of exponents to base $x$ of the factors.

\begin{prop}\label{prop:selection}
For ordered products of at most six factors of $H$
with total product in $(x,y]$, the contribution outside
the following regions is $\simeq0$. One may impose
any fixed finite list of further monomial comparisons
as in \cite[Section 6]{Profiles}.
\begin{enumerate}
\item Four factors, with all six pairs central.
\item Four factors, $A_1+A_2>\rho$, with the four pairs
between the first two and last two indices central.
\item Five factors, with the four pairs containing
the largest factor central.
\item Six factors, with all triples central.
\end{enumerate}
In each case the indicated sets and their complements
are all the central subsets.
\end{prop}

\begin{proof}
With $\rho_0$ in place of $\rho$ this is
\cite[Proposition 8.1]{Profiles}. It remains to discard
the part of the second region with
$\rho_0<A_1+A_2\le\rho$. Since $A_1-A_2\le 2\delta$,
\begin{equation}\label{eq:two-primes}
   0.27<\rho_0/2-\delta<A_2\le A_1
             \le0.3+0.8\delta<2\alpha .
\end{equation}
Thus both these factors are primes.

Use the subdivision of \cite[Section 6]{Profiles},
including the new comparison from the start. In detail,
use intervals of ratio $1+\LL^{-D'}$ in each variable.
All scales are at least $x^\alpha$ up to bounded factors.
For each nonconstant monomial comparison, on fixing the
other variables the possible discarded values of one
variable with nonzero exponent lie in a bounded number
of relative intervals of length $O(\LL^{-D'})$. Thus
the boundary contains $T\ll x\LL^{-D'+O(1)}$ tuples.
Its cost in \eqref{eq:negligible} is
$\ll\sqrt{xT}\LL^{O(1)}$ by counting divisors of $|n-a|$
and applying Cauchy's inequality with divisor moments.
Choose $D'$ large first, and require enough saving for
all retained boxes. They are polynomially many in $\LL$.

On each retained box take the two prime variables at
scales $K,L$, arranged with $K\ge L$. The remaining
two variables give a bounded weight on a bounded number
of dyads of scale $M\asymp x/(KL)$. Indeed the entire
product has at most six prime factors with multiplicity.
To check \eqref{eq:sw} for $r\le\LL^D$ with $D$ fixed,
fix one prime coprime to $dr$ and apply the prime
\SW\ theorem \cite[Corollary 5.29]{IK} on the interval
of the other prime, intersected with the required product
dyad. The endpoints have polynomial size bounded below by
a fixed power of $x$ on a nonempty interval. Excluding
prime divisors of $d$ costs at most $O(\tau(d))$ per
fixed prime, with a power saving in total. Primes not
coprime to $dr$ in the fixed position give zero on
both sides. For larger $r$ use bounded multiplicities,
$1/\ph(r)\ll r^{-1/2}$ and choose $D$ sufficiently large.

For dyads of moduli above $\sqrt x\,\LL^{-B}$,
Theorem~\ref{th:triple} now applies, using
\[
  \log_x(Q(KL)^{5/2})
       \le \frac12+\delta-\eps+\frac52\rho+o(1)
       =2-\eps+o(1).
\]
The product exceeds $Q$ by a power and
\eqref{eq:two-primes} gives the required bound on $QK$.
For the smaller moduli use the two-block multiplicative
large sieve estimate of \cite[Section 6]{Profiles} with
$B$ large enough. Its two lengths are bounded below by
fixed powers and the \SW\ condition on the prime pair
was just verified. This disposes of the new region.
\end{proof}

The remaining interval for four primes in the symmetric
example tends to $(3/10,1/3)$ as $\delta\downarrow0$.
In particular the new selection does not force both
smaller exponents to be bounded away from $1/6$.

\section{Two weights for the primes}\label{sec:counts}

Write $T_j$ for the number of ordered factorizations
into $j$ factors of $H$ retained by
Proposition~\ref{prop:selection}. In $T_4$ include both
regions with four factors. For $p,p'$ prime define
\begin{align*}
 g_0&=\rho-1/2-\delta,\\
 W(m)&=\ind_C(m)\sum_{\substack{pp'=m\\
                          |\log_x(p/p')|\le 2\delta}}1,\qquad
 J_0(m)=\ind_C(m)\sum_{\substack{pp'=m\\
                   2\delta<|\log_x(p/p')|\le g_0}}1 .
\end{align*}
These sums also count orders. Put
\begin{equation}\label{eq:weights}
 M_+=\mu^2\left(\frac{T_4}{4}-\frac{T_5}{5}+\frac{T_6}{6}\right),
 \qquad
 M_-=\frac32 P_C*(H_C-P_C-J_0/2-W/6),
\end{equation}
where $\mu^2$ acts pointwise.

\begin{prop}\label{prop:signs}
On $x<n\le2x$ both $M_+$ and $M_-$ are nonnegative,
bounded by an absolute constant, and
\[
                        P+M_+\simeq0,\qquad P-M_-\simeq0 .
\]
\end{prop}

\begin{proof}
We check the changes to \cite[Sections 9--10]{Profiles}.
On $n\le2x$ the convolution logarithm
\[
           \sum_{j=1}^6(-1)^{j-1}H^{*j}/j
\]
is the indicator of prime powers $p^i$ with $p>x^\alpha$,
weighted by $1/i$, by expanding the Euler product.
There are at most six prime factors above $x^\alpha$
in this range. Products with a repeated such prime are
negligible in \eqref{eq:negligible} by the boundary
estimate in Section~\ref{sec:profiles} applied to
$O(x^{1-\alpha})$ integers with bounded multiplicities.
Thus Proposition~\ref{prop:selection} applied to this
logarithm proves $P+M_+\simeq0$.

For a squarefree product, each partition of its primes
into eligible sets at ranks four, five and six has
respective weight $6,-24,120$ in $M_+$. A negative term
requires five or six primes. At rank five the four
smaller exponents are at most $1/6+5\delta/3$.
They differ by at most $2\delta$, and the sum of any
three is at most $1/2+\delta$. A triple containing
the largest of these four has sum at least three
times its exponent minus $4\delta$.
The largest exponent is
at least $1/3-4\delta/3$. Indeed the four central pairs
through it have sum at least $2-4\delta$ when the total
exponent is one, and at least $4(\Sigma-1/2-\delta)$
for total exponent $\Sigma\ge1$. Their sum is
$3A_1+\Sigma$.

With five primes, merge any two of the smaller primes.
They form one of the two largest blocks. These blocks
have total exponent at least $4\alpha>\rho$ and all
four mixed pairs are central, by the original pairs and
their complements. Thus six partitions of weight $6$
remain to offset the one of weight $-24$.

With six primes, a rank-five partition has one doubleton,
necessarily the largest block since $2\alpha>\Sigma-5\alpha$
for large $x$. Call a pair good when each of the four
triples through that pair gives a central partition.
If there are $b$ good pairs, there are $b$ negative terms.
Each such pair and any disjoint pair form the two largest
blocks of a retained rank-four partition. Again their
sum exceeds $\rho$ and all four mixed pairs are central.
If every triple is central we have $b=15$ and at least
$45$ such partitions, giving $6\cdot45-24\cdot15+120>0$.
Otherwise fix a failed partition into triples. Each
good pair crosses it. At most four of the six pairs
disjoint from a given good pair can be good, so at least
$6b-4b/2=4b$ distinct partitions remain. This proves
$M_+\ge0$.

For the other sign, $g_0>2\delta$ and
\[
            \alpha<(1-\rho)/2<\rho/2<2\alpha .
\]
Every prime in $J_0,W$ has exponent in
$[(1-\rho)/2,\rho/2]$. Thus these primes can equally be
counted as factors of $H$ under the same constraints.
Every product in $J_0$ occurs twice, and those in $W$
at most twice, on disjoint supports. This proves
$M_-\ge0$.

A central pair in the first region has exponents
differing by at most $2\delta$. In the second, for
a mixed pair of exponents $u>v$ and the other large
exponent $u'$ we have
$u-v=(u+u')-(v+u')>g_0$. At rank five the largest
exponent exceeds $\rho/2$, so the same gap holds
in every central pair. There is no central pair at
rank six. On expanding $P_C$ by the logarithm above,
this proves $P_C*J_0\simeq0$. Also $P_C*H_C\simeq0$
since none of the regions has a central singleton.
The identity
\[
          P+\frac32 P_C*P_C+\frac14 P_C*W\simeq0
\]
is unchanged from \cite[Section 9]{Profiles} since both $C$
and $W$ are unchanged. This gives $P-M_-\simeq0$.
Boundedness follows by counting partitions.
\end{proof}

\subsect{Masses}
Let $U_1(\delta),V_1(\delta)$ be the respective limits
of the masses of $M_+,M_-$ on $x<n\le2x$, divided by
$x/\log x$. For an unordered block of $j$ primes with
exponent sum $s$ use the density
\[
   h_j(s)=\frac{1}{j!}
   \int_{\substack{t_i>\alpha\\t_j=s-t_1-\cdots-t_{j-1}}}
         \frac{\dd t_1\cdots\dd t_{j-1}}{t_1\cdots t_j},
       \qquad h_*(s)=\sum_{j\ge1}h_j(s).
\]
Here $h_1(s)=1/s$ above $\alpha$ and zero otherwise.
For $s>2\alpha$ one has
$h_2(s)=s^{-1}\log((s-\alpha)/\alpha)$, and
$h_3(s)\le (s-3\alpha)_+^2/(12\alpha^3)$.
By the prime number theorem and Mertens' estimate the
limiting masses exist and are obtained from these
densities on the hyperplane of total exponent one
\cite[Section 12]{Profiles}. Each boundary is contained
in finitely many hyperplanes of lower dimension.

The second region contributes to $U_1$ the integral
\begin{equation}\label{eq:triangle}
       12\iiint
           \frac{h_*(u+r)h_*(u-r)}{v^2-t^2}\dd u\dd r\dd t ,
 \qquad
 \begin{gathered}
   v=1/2-u,\qquad a_0=\rho/2<u<b_0=1/2-\alpha,\\
   r,t\ge0,\quad r+t\le\delta,\quad t\le b_0-u .
 \end{gathered}
\end{equation}
Indeed the ordered sizes are $u+r,u-r,v+t,v-t$,
and the two smaller blocks are prime. The factor $12$
is $24$ orders times Jacobian two times $1/4$.
The other regions are unchanged. The first contributes
at most $\delta^3/(1/4-3\delta/2)^4$, the rank-five
contribution is nonpositive and $O(\delta^4)$, and
the last is at most $(2\delta)^5/(6\alpha^6)$, as in
\cite[Section 12]{Profiles}. The area of the section in
$r,t$ in \eqref{eq:triangle} is $\delta^2/2$ apart
from an interval of $u$ of length at most $\delta$.
We have $h_*(u\pm r)=1/u+O(\delta)$ on the region.
It follows that
\begin{align}
  U_1(\delta)
   &=6\delta^2\int_{3/10}^{1/3}\frac{\dd u}{u^2(1/2-u)^2}
                                      +O(\delta^3)\notag\\
   &=\big(32+96\log(4/3)\big)\delta^2+O(\delta^3).
                                                 \label{eq:massU}
\end{align}

For the lower weight fix the exponent $s$ of the
composite in \eqref{eq:weights}. The smaller of two prime
exponents has weight one on $[\alpha,(s-g_0)/2)$ and
$2/3$ on $[s/2-\delta,s/2]$, up to endpoints.
Three primes are kept in full. Hence
\begin{align}
 V_1(\delta)
 &=\frac32\int_{1/2-\delta}^{1/2+\delta}
  \left(\log\frac{(s-\alpha)(s-g_0)}{\alpha(s+g_0)}
        +\frac23\log\frac{s+2\delta}{s-2\delta}
        +s h_3(s)\right)\frac{\dd s}{s(1-s)}\notag\\
 &=12\log(4/3)\delta+O(\delta^2).                    \label{eq:massV}
\end{align}
In the first logarithm the limiting values of
$(s,\alpha,g_0)$ are $(1/2,1/6,1/10)$.

\section{The coefficient of the cubic bound}\label{sec:constants}

We finish the proof of Theorem~\ref{th:prime}. We first
explain the bounds at a fixed exponent. Then we use a
divisor of the modulus to save an additional factor of
order $\delta$ in the mean.

\subsect{Bounds for almost all moduli}
Use $P+M_+$ and $P-M_-$ on $x<n\le2x$ with
$x=X/2^i$, $i\ge1$, $x\ge X\exp(-\sqrt{\log X})$,
and use $P$ below these dyads. By
Proposition~\ref{prop:signs}, with half the exponent
margin, these are upper and lower weights of discrepancy
$\ll X(\log X)^{-A}$ in the sense of
\eqref{eq:negligible} for $n\le X$. Below the cutoff count
divisors of $|n-a|$, separating $n=a$. Their masses
divided by $\pi(X)$ tend respectively to $1+U_1$ and
$1-V_1$. Removing nonunits on each large dyad costs
$O(x^{1-\alpha})$ before division by $\ph(q)$, since
each prime factor there exceeds $x^\alpha$ and only
boundedly many such primes can divide $q$.
It follows by Markov's inequality, as in
\cite[proof of Theorem 2.2, Section 12]{Profiles}, that
for $1\le Q\le X^{1/2+\delta-\eps}$, off an exceptional
set of $O_{a,\delta,\eps,A}(Q(\log X)^{-A})$ moduli,
\begin{equation}\label{eq:bounds}
        1-V_1(\delta)-o(1)\le1+Z_q(X)\le1+U_1(\delta)+o(1).
\end{equation}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrr@{}}
 \toprule
 $\delta$ & Lower bound for $1-V_1(\delta)$&
              Upper bound for $1+U_1(\delta)$\\
 \midrule
 $1/4000$ & 0.99911948 & 1.00000378\\
 $0.001$ & 0.99626742 & 1.00006249\\
 $0.002$ & 0.99196586 & 1.00026282\\
 $0.003$ & 0.98708151 & 1.00062448\\
 $0.004$ & 0.98159925 & 1.00117669\\
 $0.005$ & 0.97550252 & 1.00235337\\
 $0.006$ & 0.96877325 & 1.00299990\\
 $0.007$ & 0.96139167 & 1.00436051\\
 $0.008$ & 0.95333624 & 1.00609164\\
 $0.009$ & 0.94458345 & 1.00825585\\
 $1/106$ & 0.94056171 & 1.00934728\\
 \bottomrule
\end{tabular}
\caption{Outward bounds for the relative masses.
The last row requires the margin $\eps$ in the exponent
of the modulus.}\label{tab:masses}
\end{table}

The computation in Table~\ref{tab:masses} uses the rule
in \cite[Section 13]{Profiles} with $a_0=\rho/2$ and
$g_0$ as above. Specifically, bound $\log z$ for $z\ge1$
from above by
\[
           2w\left(1+\frac{w^2}{3(1-w^2)}\right),\qquad
                   w=\frac{z-1}{z+1}.
\]
Divide each of the $u$- and $s$-intervals of
\eqref{eq:triangle} and \eqref{eq:massV} into $512$
equal parts. On a $u$-interval $[l,h]$ bound the area
by $(\delta^2-(l+\delta-b_0)_+^2)/2$. Bound the two
factors $s h_*(s)$ at $h+\delta,h$ respectively and
the denominator from below by
$(l^2-\delta^2)((1/2-h)^2-\delta^2)$.
Here $h+\delta<3\alpha$, so only $h_1,h_2$ occur.
Add the upper bounds for the other positive regions.
On an $s$-interval $[l,h]$ use the first logarithm
and the bound for $s h_3(s)$ at $h$, the second
logarithm at $l$, and the lesser endpoint value of
$s(1-s)$ below. Round each contribution to the two
subdivided integrals upwards in units of $10^{-17}$
and the final bounds outwards at eight decimals.

For an interior row, the bounds with any fixed relaxation
apply at $Q=X^{1/2+\delta}$ by continuity, using a
slightly larger parameter in \eqref{eq:bounds}.
This proves the assertion at $0.502$. At this exponent
\cite[Table 2.2]{LiH} gives the upper bound $1.0003$
for almost all moduli. The mass of a well-distributed
majorant is a separate quantity in \cite[Table 2.1]{LiH}.

\subsect{Mean weight after the divisor test}
Write $\theta=1/2+\delta$ and $Q=X^\theta$.
Use $0<\delta<1/106$ and put
\[
     b_*=(4-7\theta)/5,\qquad
     F_b(c)=\int_0^c\omega((\theta-t)/b)\frac{\dd t}{b}.
\]
For $b$ close to $b_*$ and $0<c<b/2$, the limiting
probability of having no divisor in $(X^c,X^b]$ is
$F_b(c)$ \cite[Section 14]{Profiles}. Indeed the product
of the prime powers supported on primes at most $X^b$
must be at most $X^c$, since a first crossing by factors
at most $X^c$ would yield a divisor at most $X^{2c}$.
Thus $q=dn$ uniquely with $d\le X^c$, $P^-(n)>X^b$.
Buchstab's density for $n$ and partial summation over
$d$ with weight $1/\ph(d)$ give the integral above.

Use a parameter $\Delta$ in $(\delta,1/106]$ in the
construction of $M_+$. Write $m_\Delta(\mathbf t)$ for
the resulting weight of a squarefree product with $k$
prime exponents $\mathbf t=(t_1,\ldots,t_k)$, using
the full count in \eqref{eq:weights}. On the simplexes
$\sum t_i=1$ with $4\le k\le6$ and $t_i>\alpha(\Delta)$,
put
\begin{align*}
 \dd\mu_\Delta(\mathbf t)
   &=\frac{m_\Delta(\mathbf t)}{k!}
          \frac{\dd t_1\cdots\dd t_{k-1}}{t_1\cdots t_k},\\
 \sigma(\mathbf t)&=\min_{\varnothing\ne S\subsetneq\{1,\ldots,k\}}
                 \left|\sum_{i\in S}t_i-\tfrac12\right|.
\end{align*}
The measure is nonnegative, has mass $U_1(\Delta)$ and
is supported on $\sigma\le\Delta$.

We recall the argument of \cite[Theorem 14.1]{Profiles}
to specify its dependence on the new cutoff.
Split the weight according to a finite partition of
$[0,\Delta]$ for $\sigma$. Partition the lists of prime
exponents, keeping together all contributions to the
weight of one integer. For a part with upper endpoint
$u$, subtract that part of $M_+$ from the majorant on
moduli having a divisor
\begin{equation}\label{eq:mod}
            X^{\delta+u+\eta}<d\le X^b ,
\end{equation}
where $b<b_*$ is close to $b_*$, $\eta>0$ is small
and $2(\delta+\Delta+\eta)<b$.
The remaining weight majorizes $P$.

The subtracted part has negligible discrepancy summed
over those moduli. In fact the choice of a minimizing
subset, with a fixed rule for ties, and all the
restrictions in $m_\Delta$ are given by finitely many
linear comparisons on the prime exponents. The new
test $A_1+A_2>\rho(\Delta)$ is of exactly this form.
Subdivide as in Section~\ref{sec:profiles} and group at
the chosen subset. Both groups are rough, have bounded
multiplicity and satisfy \eqref{eq:sw} by fixing all
but one prime. The chosen group has scale $N'$ with
$|\log_X N'-1/2|\le u+o(1)$. For $d\sim Q_1$,
$q/d\sim Q_2$ we have
\[
       Q_1^{12}Q_2^7\ll X^{7\theta+5b},\qquad
       Q_2\le X^{1/2-u-\eta+o(1)} .
\]
Thus $Q_1^{12}Q_2^7<x^{4-19\xi}$ and
$x^\xi Q_2<N'<x^{1-6\xi}/Q_2$ with a fixed $\xi>0$
on the large dyads. This is the application of
\cite[Proposition 8.2]{MayI} in \cite[Section 14]{Profiles}.
Counting more than one eligible divisor is harmless in
the bound by absolute values.

Bound the positive prime error by the discrepancy of
the remaining majorant and its excess mass divided by
$\ph(q)$. For the signed error we use the unconditional
part of \cite[Theorem 6.2 and following remark]{Drap}
as in \cite[Section 11]{Profiles}. It gives
\[
  \sum_{\substack{q\sim Q\\(q,a)=1}}
      \left(\pi(X;q,a)-\frac{\pi(X)}{\ph(q)}\right)
                    \ll_{a,A} X(\log X)^{-A}.
\]
Indeed on $X\exp(-\sqrt{\log X})\le t\le X$ we have
$2Q\le t^{3/4}$, within the range of the remark.
The possible exceptional character of conductor $f$
contributes $\ll t(\log X)^2/\ph(f)$ to the estimate
for the von Mangoldt function by summing $1/\ph(q)$
over multiples of $f$. This suffices if $f$ exceeds
a large power of $\log X$. For smaller $f$ use
\SW\ for the primitive character, with a cost
$O((\log X)^2)$ for primes dividing $q$ before the
division by $\ph(q)$. Apply partial summation on this
interval. Below it use the divisor bound in mean on
$|n-a|$, separating $n=a$. The proper prime powers
cost $O_a(X^{1/2+o(1)}+Q\log X)$ in all by the divisor
bound. Replacing the count of primes coprime to $q$
by $\pi(X)$ in the mean costs $O((\log X)^{O(1)})$.

Thus we may double the positive part using
$|t|=2t_+-t$. The limiting
probability of retaining the part above is
$F_b(\delta+u+\eta)$. Take the limit superior in $X$,
then let the mesh tend to zero, $\eta\downarrow0$,
$b\uparrow b_*$ and $\Delta\downarrow\delta$. All
boundaries have measure zero and all weights are bounded.
We obtain
\begin{equation}\label{eq:final}
         \limsup_{X\to\infty}\E\abs{Z_q(X)}
              \le 2\int F_{b_*}(\delta+\sigma(\mathbf t))
                                  \dd\mu_\delta(\mathbf t).
\end{equation}

\subsect{The first term}
For $c\le2\delta$ we have
$F_{b_*}(c)=10\omega(5)c+O(\delta^2)$ by local
Lipschitz continuity of $\omega$ near $5$.
To within $O(\delta^3)$ in mass we may keep only four
primes, $3/10<u<1/3$ in \eqref{eq:triangle}, and the
whole triangle $r,t\ge0$, $r+t\le\delta$.
Indeed a composite large block adds only $O(\delta)$
to its density and the other errors were estimated
in \eqref{eq:massU}. The closest partition has
$\sigma=|r-t|$ since all nonmixed distances stay bounded
away from zero. The leading density is constant in $r,t$
at fixed $u$, and
\[
     \int_{r,t\ge0,\ r+t\le\delta}|r-t|\dd r\dd t=\delta^3/6.
\]
Thus $\delta+\sigma$ has mean $4\delta/3$ to first
order. Equations \eqref{eq:final} and \eqref{eq:massU}
give \eqref{eq:cubic}.

To enclose the coefficient, integrate the recurrence for
$t\omega(t)$ in steps of $1/20000$ up to $5$. Bound
$\omega(t)$ on each delayed interval by combining the
endpoint bounds on its nondecreasing numerator and on
$t$, rounding each increment outwards in units of
$10^{-14}$. Use the first six terms in the odd series
for $\log(4/3)$ with $w=1/7$ and bound the tail by
$2w^{13}/(13(1-w^2))$. This gives the claimed strict
bounds and finishes the proof of Theorem~\ref{th:prime}.

\clearpage
\subsect{Acknowledgement}
I thank Runbo Li for drawing my attention to the
distribution of products of primes in a fixed residue
class beyond the square root for unrestricted moduli.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews. The supplement \texttt{TwoLevels.lean}
checks selected identities and inequalities.
The script \texttt{local\_checks.py} tests finite
congruence calculations and reproduces the numerical
bounds. These checks do not establish the analytic
estimates. The proofs are proposed arguments. No part is
claimed to have been verified and understood by a human.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\raggedright

\endgroup

\end{document}